\documentclass[11pt,a4paper]{article}
\usepackage[margin=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,bm}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,booktabs,array}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black]{hyperref}
\usepackage{fancyhdr}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}\newtheorem*{definition}{Definition}
\newcommand{\id}{\mathrm{id}}
\newcommand{\Tr}{\operatorname{Tr}}

\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}

\newcommand{\lin}{\operatorname{span}}

\newtheorem{example}[theorem]{Example}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\E}{\mathbb E}

\newcommand{\A}{\mathcal A}
\newcommand{\B}{\mathcal B}
\newcommand{\K}{\mathcal K}
\newcommand{\I}{I}
\newcommand{\dfac}{d_{\rm fac}}
\newcommand{\eps}{\varepsilon}
\newcommand{\HS}{\mathrm{HS}}
\newcommand{\ran}{\operatorname{ran}}

\newcommand{\Lie}{\operatorname{Lie}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\g}{\mathfrak g}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{\mbox{arXiv:#1}}}
\allowdisplaybreaks[2]
\hypersetup{pdfauthor={Yangcheng Li},pdftitle={Recovering Hidden Quantum Subsystems from Two-Copy Preparation Moments},pdfsubject={Tensor product structures and uniform stability},pdfdisplaydoctitle=true}
\title{\vspace{-1.6em}\bfseries Recovering Hidden Quantum Subsystems\\[.15em] from Two-Copy Preparation Moments}
\author{Yangcheng Li\\[.3em]
\small School of Mathematical Sciences, South China Normal University\\
\small Guangzhou, China\\[.15em]
\small\href{mailto:liyc@m.scnu.edu.cn}{\texttt{liyc@m.scnu.edu.cn}}}
\date{}
\begin{document}
\maketitle
\thispagestyle{plain}
\vspace{-1.1em}
\begin{abstract}
Can independent preparations reveal which observables act on the
same quantum subsystem? We study the averaged state of two copies
of the same draw, with the tensor product structure unknown. If the
preparation states have scalar common commutant, this moment determines
a unique finest family of independent matrix factors. Every compatible
decomposition groups these factors. On qubits, two noncommuting states
per site suffice. For balanced sources in a compact family of
irreducible prime moments of bounded local dimension, the factor
error is at most a constant times the square root of the trace norm
error, uniformly in the number of sites. A fixed biased source can
violate every uniform power bound. For independent qubit projective
two-designs, including the uniform six-state ensemble, we determine
the modulus of continuity up to numerical constants. On $N$ sites the Lipschitz
constant grows as $[3/(1+\sqrt2)]^{N-1}$, while the optimal uniform
H\"older exponent is $[2\log_2(3/(1+1/\sqrt2))]^{-1}=0.6146967620\ldots$.
The proof gives a sharp input-dependent R\'enyi entropy bound for
tensor powers of the universal qubit cloning channel and classifies
all equality cases.
\end{abstract}

\section{Introduction}

Suppose a source prepares a product of independently drawn local states.
A fixed unknown unitary scrambles the product before it reaches the
laboratory. Which laboratory observables act on just one of the
original subsystems? Even exact knowledge of the mean state can leave
this question completely open. If every local mean is maximally mixed,
the global mean is $I/D$ for every tensor product structure on $\C^D$.

Now let the source supply two copies of the \emph{same} draw on each
run, with the same unitary applied to both copies. Joint tomography
gives access to the moment
\[
 \Omega=\E(\rho\otimes\rho),\qquad
 \rho=U(\rho_1\otimes\cdots\otimes\rho_N)U^* .
\]
The local laws, the site dimensions, $N$ and $U$ are unknown.
Independent draws for the two registers would give only the tensor
square of the mean. The correlations retained in $\Omega$ can identify
the embedded algebras of local observables.

For example, let each qubit source choose between $|0\rangle$ and
$|+\rangle$ with unknown positive probabilities. The two-copy moment
identifies all the qubit algebras, even though each local moment map
has rank only two. Replacing $|+\rangle$ by $|1\rangle$ at two sites
destroys uniqueness. A controlled sign on those sites preserves every
prepared state while changing the algebras. Section~\ref{sec:examples}
gives the exact criterion when the sites are known to be qubits.

\paragraph{What can be recovered.}
One can always group independent sources into larger ones. The
intrinsic target is therefore the finest compatible decomposition.
Theorem~\ref{thm:exact} shows that it is unique when the only operators
commuting with every preparation state are scalars. Every other
compatible decomposition is obtained by grouping its factors.
The conclusion concerns explanations of the observed moment.
It does not identify the full probability law.

\paragraph{Relation to the Relational Dynamics project.}
This paper develops a question from the author's
\emph{Relational Dynamics} monograph
\cite[Theorem~5.1 and Problem~A.22]{RD}. The earlier result assumes
invariance of the moment under independent local conjugations and
allows correlated local purities. Its proof recovers active sites from
the symmetries of the moment. Here we assume independence and allow
anisotropic local laws. The unitary symmetries of the moment can then
reduce to scalar phases. Our construction takes a power of the moment
map, represents it by a positive definite two-copy matrix and takes a
logarithm. This turns independent products into sums. The logarithm
generates a Lie algebra whose simple ideals form the vertices of a
graph. Its connected components give the finest factors.

Companion papers study Hamiltonian directions from stationary
marginals on known sites \cite{Stationary}, prediction with
hidden sites and thermal data \cite{Prediction}, and the cost
of predicting a distant spin on a known chain \cite{Distance}.
The factorization and stability proofs here are self-contained.

\paragraph{Stability and sharp rates.}
We measure factor error by the largest gap between matched local
observable spaces in Hilbert--Schmidt geometry, minimized over
dimension-preserving matches. For balanced preparations, meaning
that every local mean is maximally mixed, Theorem~\ref{thm:balanced}
gives a bound independent of the number of sites. The local moments
range over a fixed compact family of irreducible prime moments of
bounded dimension. The bound is linear in a map norm and of order
$\sqrt\delta$ in the ordinary trace norm error
$\delta=\|\Omega-\Omega'\|_{S_1}$. For biased sources,
Theorem~\ref{thm:relative} gives a linear estimate under a relative
error hypothesis. Proposition~\ref{prop:bias} exhibits a single biased
qubit source for which exponentially small trace errors coexist with
factor distance one.

For independent qubit projective two-designs the stability law takes
a particularly simple form. Over pairs of embeddings on $N\ge2$
sites with $\delta\le t$, the worst factor error satisfies
\[
 \omega_N(t)\asymp
 \min\left\{1,\ t^{q_0},\
    \left(\frac{3}{1+\sqrt2}\right)^{N-1}t\right\},
 \qquad q_0=\frac{1}{2\log_2(3/(1+1/\sqrt2))}.
\]
The comparison constants are numerical. Thus an exponentially growing
Lipschitz constant and a sharp uniform H\"older bound describe different
ranges of the same error curve (Theorem~\ref{thm:rates} and
Corollary~\ref{prop:modulus}). A rotation controlled by a product
projection gives the lower bound at every scale.

The upper bound requires a sharp estimate for compression to the
tensor product of local symmetric squares. After rescaling, the
one-site compression is the universal $1\to2$ qubit cloner
\cite{werner}. Theorem~\ref{thm:sharp} bounds the output R\'enyi
entropy in terms of the input entropy for every tensor power.
For a rank-$K$ projection the resulting compression bound improves
the fixed-trace estimate by $K^{1/(2q_0)-1/2}$. This gain controls
large subspaces, including entangled ones. The proof combines a
two-block trace inequality with a simultaneous balancing of two
traces on a qubit. Sections~\ref{sec:cbgap} and~\ref{sec:binary}
compare the result with complete reverse hypercontractivity and give
a conditional entropy inequality for a bit with quantum side information.

\paragraph{Related inverse problems.}
Observable algebras specify subsystems in the framework of Zanardi,
Lidar and Lloyd \cite{zll}. Sorkin reconstructs two factors from the
family of simple tensors \cite{sorkin}. Friedland et al.~\cite{flps}
classify linear automorphisms preserving the set of separable states.
A locality assumption constrains which tensor product structures
can realize a Hamiltonian spectrum \cite{CPR}. Blind process
tomography uses statistics of unknown preparations to identify a
process \cite{deville}.

An exact special case follows from earlier work on tensor product
structures. For two qubits Hulse and Schumacher
\cite[Secs.~IV--V]{HS} showed that the ray of two singlets
$|\Lambda\rangle$, one per site across copies, fixes the
decomposition up to exchange. For independent local projective
two-designs each local moment is the symmetric projector divided
by three. The global symmetric square splits into the product of
the two symmetric squares and the product of the two antisymmetric
squares. Thus, with $\Pi_{\rm sym}$ the global symmetric projector,
\[
 9\Omega=\Pi_{\rm sym}-|\Lambda\rangle\langle\Lambda| .
\]
More generally, when both models have the same prescribed local
dimensions and independent local projective two-designs,
$\psi^{\otimes 2}$ for a unit vector $\psi$ lies in the support of
$\Omega$ precisely when $\psi$ is fully product. Indeed each
local swap must fix this vector, and its expectation equals the
purity of the corresponding marginal. Equality of moments thus
identifies the set of product rays. Theorem~5 of \cite{flps}
then gives uniqueness up to local coordinates and permutation,
since unitary conjugation restricts to a multiplicative map
on each site algebra and excludes transposition there.
Theorem~\ref{thm:exact} allows unknown dimensions and local laws.
For qubit two-designs our emphasis is the sharp stability estimate.

A closely related task is to recover product blocks of a single
unknown pure state scrambled by a Clifford unitary. Haug \cite{haug}
and Aguilar et al.~\cite{aguilar} exploit structure in Bell samples
to learn such blocks. In our setting the state can change on each
run. The data consist of the ensemble moment $\Omega$, the unitary
is unrestricted, and the target is the family of embedded matrix
algebras. A single fixed pure state in dimension $D\ge2$ would
violate our scalar-commutant hypothesis.

\paragraph{Scope.}
The estimates compare two exact models through their full moments.
The two copies specify the order of the moment. Estimating it can
require many runs. We make no efficiency claim for tomography or
model fitting, and the reconstruction uses no time series or
Hamiltonian.

\section{Independent moments and their finest factors}\label{sec:exact}

For $D\ge2$ write $\mathbb M_D=M_D(\C)$, $\tau_D=\Tr/D$ and $\|x\|_p=(\tau_D|x|^p)^{1/p}$ for $0<p<\infty$, omitting the dimension when clear. We use the operator norm at $p=\infty$. The unnormalized trace norm is $\|x\|_{S_1}=\Tr|x|$. Use the normalized Hilbert--Schmidt inner product $\tau_D(x^*y)$. A factorization consists of pairwise commuting unital full matrix subalgebras $\A_i\simeq\mathbb M_{d_i}$, $d_i\ge2$, that generate $\mathbb M_D$ and realize its tensor product. They specify the subsystems up to local coordinates and permutation. Write $\A_i^\circ$ for the traceless part, restricting to Hermitian elements when using real Lie algebras. We use the Hermitian Lie bracket $i[x,y]$ with $[x,y]=xy-yx$.

For a probability law of density matrices $\rho$ set
\begin{equation}\label{eq:data}
 \Omega=\E(\rho\otimes\rho),\qquad
 C(x)=D\,\E\big[\Tr(\rho x)\rho\big],\qquad
 \tau_D(aC(b))=\Tr((a\otimes b)\Omega).
\end{equation}
The law can be continuous. The map $C$ is self-adjoint and positive semidefinite as a Hilbert space operator, and completely positive as a map of matrices. Its range is the complex span of the support of the law, since
$\tau_D(x^* C(x))=\E|\Tr(\rho x)|^2$ and the kernel is exactly the
orthogonal complement of that span by continuity. Call the moment \emph{irreducible} if the commutant of this range consists of scalars. This is equivalent to generation of $\mathbb M_D$ as a unital $*$-algebra.

\begin{definition}
A factorization is \emph{compatible} if, after pairing the two copies of each site, $\Omega=\bigotimes_i\Omega_i$ with $\Omega_i$ the two-copy marginal on that site. Equivalently $C=\bigotimes_i C_i$. A moment is \emph{prime} if its only compatible factorization consists of one factor.
\end{definition}

Indeed the marginals are themselves moments of the reduced random states, and their product can always be realized by independent draws of those states. Compatibility asserts the existence of this explanation. Higher moments of the actual law can still carry other information. A decomposition into primes will be called a finest decomposition.

\begin{theorem}[Finest independent factors]\label{thm:exact}
Every irreducible moment determines a unique finest compatible factorization of $\mathbb M_D$, as an unordered family of embedded matrix algebras. Its compatible factorizations are exactly the groupings of this family. For prescribed site dimensions, a compatible decomposition
exists and is unique precisely when there is exactly one unordered
grouping of the finest factors with those dimension products.
\end{theorem}

\subsection{A positive matrix from a power of the moment map}

For an integer $k\ge1$ let $M_k$ represent $C^k$ by
\begin{equation}\label{eq:mk}
 (\tau_D\otimes\tau_D)\big(M_k(a\otimes b)\big)
       =\tau_D(aC^k(b)).
\end{equation}
In particular $M_1=D^2\Omega$. For independent copies $\rho_1,\ldots,\rho_k$ of the random variable $\rho$, multiplication of the maps in \eqref{eq:data} gives
\begin{equation}\label{eq:chain}
 M_k=D^{k+1}\E\left[\rho_1\otimes\rho_k
         \prod_{j=1}^{k-1}\Tr(\rho_j\rho_{j+1})\right].
\end{equation}
The empty product equals one. This expression uses only the given moment, even for $k>2$. It is positive semidefinite, invariant under exchange of the two copies, and multiplicative on independent factors.

\begin{lemma}\label{lem:pd}
For an irreducible moment $M_k$ is positive definite for $k\ge D$. If one compatible decomposition has irreducible factors of sizes at most $d_*$, $k\ge d_*$ suffices. Whenever $M_k>0$, the left contractions of $\log M_k$ generate the same unital $*$-algebra as $\ran C$.
\end{lemma}
\begin{proof}
Join two support states when their ranges are nonorthogonal. Starting at a support state $\sigma$, let $V_l$ be the span of ranges reachable in at most $l$ edges. If $V_{l+1}=V_l$, every support range is contained in $V_l$ or orthogonal to it. The projection onto $V_l$ then commutes with the whole support. Thus $V_{D-1}=\C^D$. Repetitions of the terminal vertex extend any shorter path. The range of the positive integral in \eqref{eq:chain} contains the endpoint product ranges of every path of support states with positive successive overlaps. To see this, a vector in the kernel has a nonnegative continuous integrand of zero integral, hence it vanishes on the entire product support. For fixed $\sigma$, the endpoint ranges therefore span $\ran\sigma\otimes\C^D$. Varying $\sigma$ proves strict positivity. The local assertion follows by multiplication.

The contractions $(\id\otimes\tau)(M_k(I\otimes b))=C^k(b)$ span
$\ran C^k=\ran C$ by self-adjointness. For any unital $*$-algebra $\A$, membership of $M_k$ in $\A\otimes\mathbb M_D$ is equivalent to membership of $\log M_k$ there, by functional calculus in both directions. This proves the last assertion.
\end{proof}

\begin{remark}\label{rem:path}
The length bound is sharp for this construction. Take the pure states with vectors $e_1$ and $(e_{j-1}+e_j)/\sqrt2$, $2\le j\le D$, with positive weights. The vectors form a basis and their overlap graph is a path. An operator commuting with every projector has all these vectors as eigenvectors with equal eigenvalues along edges. For $k<D$ the ordered pair of endpoints is missing from the range expansion of $M_k$ in the product of this basis with itself.
\end{remark}

\subsection{A graph on the simple ideals}

Choose any $k$ with $M_k>0$. Split off the two partial traces, in normalized coordinates,
\begin{equation}\label{eq:log}
 L=\log M_k=cI+h\otimes I+I\otimes h+J,\qquad
 \tau(h)=0,\quad (\tau\otimes\id)J=(\id\otimes\tau)J=0 .
\end{equation}
Also write $J(v)=(\id\otimes\tau)(J(I\otimes v))$. It is a self-adjoint map on the real traceless Hermitian space. Form $\g=\Lie_{\R}(h,\ran J)$. Contracting $L$ against $I$ gives $cI+h$, and against traceless $v$
gives $J(v)+\tau(hv)I$. Lemma~\ref{lem:pd} therefore gives irreducibility. A compact Lie algebra is the sum of its center and its semisimple part. The center here is scalar and traceless, hence zero. Write $\g=\bigoplus_\alpha\mathfrak s_\alpha$ for its simple ideals. Each ideal generates a matrix factor. Indeed a central element of the algebra it generates commutes with all other ideals and hence is scalar. The factors commute and generate the full algebra. The multiplication
map from their tensor product is a unital surjection from a simple
algebra, hence an isomorphism. This is the usual tensor product description of an irreducible representation of a compact semisimple Lie algebra, see also \cite{zeier}.

Let $\Pi_\alpha$ be the orthogonal projection onto $\mathfrak s_\alpha$. Join distinct vertices $\alpha,\gamma$ precisely when
\begin{equation}\label{eq:edge}
                  \Pi_\alpha J\Pi_\gamma\ne0 .
\end{equation}
For each connected component take the matrix algebra generated by its ideals.

\begin{proof}[Proof of Theorem~\ref{thm:exact}]
First consider any compatible decomposition. Every local moment is irreducible, since a local commutant element lifts to a global one. As $M_k$ is a product of positive definite matrices, $L$ is the sum of their logarithms. Thus $h=\sum_i h_i$ and $J$ is the sum of the single-site $J_i$ on paired copies. Let $\g_i=\Lie_{\R}(h_i,\ran J_i)$. We have $\g\subseteq\bigoplus_i\g_i$, and its projection onto each $\g_i$ is onto. Moreover, $\ran J_i$ is individually in $\g$, by contraction against traceless operators supported at site $i$. The intersection $\g\cap\g_i$ is an ideal of $\g_i$, by surjectivity of the projection. Modulo this ideal the only generator left is $h_i$. The quotient is abelian, hence zero by semisimplicity of $\g_i$. Thus $\g=\bigoplus_i\g_i$. A simple ideal with nonzero projection onto $\g_i$ has nonzero
bracket with $\g_i$, hence nonzero intersection with it. By simplicity
it belongs to that site. No edge can cross sites. Every compatible decomposition therefore groups the indicated components.

Conversely, $J$ lies in $\g\otimes\g$ by symmetry and the definition of the range. Distinct simple ideals are orthogonal for the invariant trace inner product. Consequently any grouping of graph components gives a sum of local terms in \eqref{eq:log}. Exponentiating yields $M_k=\bigotimes_j B_j$ with $B_j>0$ on paired copies, the scalar being distributed arbitrarily among the terms. In the pairing \eqref{eq:mk} this gives $C^k=\bigotimes_j T_j$. Each $B_j$ is swap invariant. Each $T_j$ is self-adjoint and positive semidefinite as a Hilbert space operator, since testing $C^k$ on a single factor multiplies its quadratic form by $\prod_{l\ne j}\tau(B_l)>0$. Positivity of $B_j$ alone would not imply this last property. Uniqueness of the positive semidefinite root now gives $C=\bigotimes_j T_j^{1/k}$. Put $R_j=T_j^{1/k}$ and $a_j=\tau_j(R_j(I))$ with $\tau_j$ the
normalized trace on the grouped site. Then $a_j\ge0$ and
$\prod_j a_j=\tau_D(C(I))=1$. For local $x,y$, using their natural embeddings,
\[
 \tau_j(xR_j(y)/a_j)=\tau_D(xC(y))=\Tr((x\otimes y)\Omega_j).
\]
Thus $R_j/a_j$ is the observed marginal map, so the grouping is compatible, including the grouping into individual components. A further splitting of a component would refine this compatible
decomposition, which the first part excludes. A grouped algebra
contains exactly its assigned factors, since every other factor
commutes with it and its center is scalar. This proves the assertions.
\end{proof}

\begin{lemma}\label{lem:productirr}
An independent product of irreducible moments is irreducible.
\end{lemma}
\begin{proof}
Fix a site. The global range contains $x\otimes b$ for every Hermitian $x$ in the local range and $b$ the product of the remaining mean states. Each mean is invertible, since its kernel projection commutes with the local support. In an eigenbasis of $b$, a block $z$ of any commutant element satisfies $t xz=u zx$ for all such $x$, where $t,u>0$. Taking adjoints shows that $z^*z$ and $zz^*$ commute with every $x$. A nonzero block is therefore proportional to a unitary. Testing on the local mean and taking traces gives $t=u$, so the block is scalar. This holds for every site.
\end{proof}

\section{How many preparations are needed?}\label{sec:examples}

\begin{corollary}[Qubits]\label{cor:qubit}
Suppose the hidden sites are qubits with independent preparations. If each local support contains two noncommuting states, the two-copy moment uniquely determines the embedded qubits, up to permutation. Any three distinct pure states at each site suffice. Three is the least number of distinct pure states guaranteeing this for every choice of rays when $N\ge2$.
\end{corollary}
\begin{proof}
Two noncommuting Hermitian $2\times2$ matrices have scalar common commutant. Equivalently the Bloch vectors are linearly independent. Apply Lemma~\ref{lem:productirr} and Theorem~\ref{thm:exact}, using primality of dimension two. Three distinct points on the Bloch sphere cannot all lie on one diameter. Conversely two orthogonal rays per site can be prepared in a common diagonal basis. A controlled sign on two sites fixes every product projector but takes $X_1$ to $X_1Z_2$, changing the embedded factors.
\end{proof}

\begin{remark}
The decisive condition in this sufficient test is on directions from the center of the Bloch ball. Two distinct nonorthogonal pure states already suffice. Even arbitrarily many different mixed states can lie on a single diameter. More generally two reducible sites with nontrivial commuting projections $p,q$ admit a symmetry $I-2p\otimes q$. It maps a matrix unit between the two sectors of $p$ to that unit times $I-2q$, so it does change the factorization. These examples establish worst-case failures. The presence of just one reducible site need not destroy uniqueness.
\end{remark}

\begin{proposition}[Local dimension $d$]\label{prop:minimum}
Two mixed states suffice to realize a prime irreducible moment for any $d\ge2$. With pure states the least support size for such a moment is $d$.
\end{proposition}
\begin{proof}
Take a full-rank diagonal density matrix with simple spectrum and another full-rank density matrix whose off-diagonal entries in that basis are all nonzero. The intersection of their commutants consists of scalars. With strictly positive probabilities the map has rank two. In a nontrivial independent splitting each local moment would be irreducible and have rank at least two, contradicting multiplicativity of rank. One state always has a nonscalar commutant.

Fewer than $d$ pure states leave a common orthogonal complement. For attainment use the path in Remark~\ref{rem:path} with $D=d$. Let its basis vectors be $v_j$. The support of $\Omega$ is $\lin\{v_j\otimes v_j\}$. A vector $w\otimes w$ in this span forces $w$ to be proportional to one $v_j$, by expansion in the tensor basis. Every state in any realization must be pure, since the full support is symmetric and the tensor square of a range of dimension at least two contains an antisymmetric vector. In an independent splitting both local sources would therefore be pure and irreducible. Each would contain two distinct nonorthogonal rays, since otherwise all its projectors would commute. Their four products are pairwise nonorthogonal, contradicting the path graph.
\end{proof}

\paragraph{What the data determine.}
For example, two independent irreducible qubits regarded as one four-dimensional source have an irreducible moment. Its finest factors are the qubits. When a second such source is present, the assignment of the four qubits to two four-dimensional sites cannot be inferred without further restrictions. This distinction persists in the stability problem.

\paragraph{Distance convention.}
Write $E_\A$ for trace-preserving conditional expectation onto $\A$, the orthogonal projection in normalized Hilbert--Schmidt norm. For two lists of factors put
\begin{equation}\label{eq:metric}
 \dfac=\min_\pi\max_i\|E_{\A_i}-E_{\B_{\pi(i)}}\|_{2\to2},
 \qquad \delta=\|\Omega-\Omega'\|_{S_1}.
\end{equation}
Minimize over dimension-preserving bijections and set the distance to one if there is none. Removing the shared scalar direction leaves the same distance. Two distinct sites in a list have orthogonal traceless parts. A matching with all distances below $1/2$ is therefore unique.

\subsection{A complete test when the factors are known to be qubits}\label{sec:exception}

One commuting site deserves separate treatment. In this subsection we compare independent decompositions into $N\ge2$ qubits only. Call a site \emph{classical} if its support consists of commuting states, and \emph{binary} if it consists of two orthogonal pure states of positive probability. For a qubit with Bloch vector $r$, put $m=\E r$ and $G=\E rr^{\mathsf T}$. Its two-copy moment is exactly specified by $(m,G)$.
A site is classical exactly when $\rank G\le1$, since $\ker G$
consists of the directions orthogonal to the support of $r$.
Its mean is invertible precisely when $|m|<1$. At a classical
site with invertible mean, binarity is equivalent to $\Tr G=1$.
Indeed $\E|r|^2=1$ forces $|r|=1$ almost surely, and invertibility
then requires both endpoints of the diameter.

\begin{theorem}\label{thm:complete}
The embedded qubits are unique precisely in the following cases.
\begin{enumerate}
 \item No site is classical.
 \item Exactly one site is classical, its mean is invertible, and it is not binary.
 \item Exactly one site is classical and it is binary. On the remaining sites $m_i\times G_i m_i\ne0$ for each $i$, and no two pairs $(m_i,G_i)$ are equivalent under a proper rotation.
\end{enumerate}
Equivalence here means $(m_j,G_j)=(R m_i,R G_i R^{\mathsf T})$ for some $R\in SO(3)$.
\end{theorem}
\begin{proof}
A singular mean on a qubit forces the state to be a fixed pure state. A controlled sign on its unused direction and any nontrivial direction of another qubit fixes the preparations and changes the factors. Two classical sites fail by the same controlled sign argument given above. Case 1 follows from Corollary~\ref{cor:qubit}. We can thus assume invertible means and exactly one classical site in the given representation.
The global mean $\Tr_2\Omega$ is then invertible, so every
competing product representation also has invertible local means.

For any candidate representation use $M_2$ from \eqref{eq:mk}. Each nonclassical site has positive definite local $M_2$ by Lemma~\ref{lem:pd}. A classical site with invertible mean that is not binary has a full-rank state in its support, which also gives positive definite $M_2$. A binary site has support projection $p_0\otimes p_0+p_1\otimes p_1$ for its local $M_2$, with $p_0,p_1$ the two rank-one projectors.

In case 2 every candidate has positive definite $M_2$. Its Lie algebra from \eqref{eq:log} lies in the sum of the local algebras of traceless Hermitian matrices, with at most a diagonal direction on each classical site. The projection onto every nonclassical site is the full three-dimensional Lie algebra, since a proper Lie subalgebra of the Pauli space is at most one-dimensional. The ideal argument in Theorem~\ref{thm:exact} puts each such algebra individually in $\g$. Thus $[\g,\g]$ in the Hermitian bracket recovers exactly the nonclassical sites as simple ideals, in any representation. There are $N-1$ of these. Their joint commutant gives the remaining factor.

In case 3 the support projection of the global $M_2$ is $P=\sum_{s=0}^1 p_s\otimes p_s$, now with $p_s$ the two sector projections on the full space. The solutions of $(x\otimes I-I\otimes x)P=0$ are exactly $\lin\{p_0,p_1\}$, since on each sector $x$ must be scalar with no leakage out of it. More generally $b$ binary sites give $2^b$ such sectors by the same argument. The two minimal projections of this solution algebra give the
sectors intrinsically, and every candidate has one binary site. Return now to the observed $\Omega$. In the given representation
$\Omega$ has blocks only on the two spaces $\ran(p_s\otimes p_s)$.
The trace of each such block is the corresponding binary probability.
Dividing the block of $\Omega$ by that trace gives the moment $\Theta$ of the remaining $N-1$ sites, up to identification of the two sector spaces. Its irreducibility excludes any additional classical site.

Fix labels for the sectors. A compatible tensor product must identify one sector with the other by a unitary transporting their normalized two-copy moments. Conversely, each such identification gives an independent decomposition by using the unique qubit algebras of the first sector on both, transported by this unitary. The binary algebra contains the corresponding off-diagonal identification as a matrix unit. Two identifications yield the same algebra exactly when they differ by a scalar phase, since the corner $p_0\A_{\rm binary}p_1$ is one-dimensional. Uniqueness is therefore equivalent to the unitary stabilizer of $\Theta$ being scalar.

By Corollary~\ref{cor:qubit} a stabilizing unitary permutes the remaining matrix factors. After removing the permutation, it is a tensor product of local unitaries up to phase, because automorphisms of full matrix algebras are inner. Local unitary conjugations induce exactly the proper rotations. A rotation fixing $m$ and $G$ fixes $Gm$ as well. If $m,Gm$ are independent this forces the identity. Otherwise a half-turn about the direction of $m$ preserves both when $m\ne0$, and a half-turn about a principal axis works when $m=0$. Finally, a permutation symmetry moving a site exists exactly when two local pairs are equivalent. These are precisely the tests in case 3.
\end{proof}

\paragraph{Recovery with trivial continuous symmetry.}
Return to the opening example and take distinct probabilities $p_i\in(1/2,1)$ for $|0\rangle$. With axes in the order $X,Y,Z$ one has
$m_i=(1-p_i,0,p_i)$ and $G_i=\diag(1-p_i,0,p_i)$. The cross products in Theorem~\ref{thm:complete} are nonzero, and the spectra of the $G_i$ distinguish the sites. The last part of the proof shows that the global moment has only scalar unitary symmetries. Its symmetry Lie algebra therefore contains no traceless directions, although the logarithmic construction recovers every site. With one additional binary source even that source is identifiable, since the two sectors admit only one alignment up to phase.

\section{Uniform stability for balanced preparations}\label{sec:balanced}

Call a local moment \emph{balanced} if its mean state is \(I/d\).
Throughout Sections~\ref{sec:balanced} and~\ref{sec:relative},
$d_*$ is an integer and compactness is taken in the finite disjoint
union of the local moment spaces in the indicated dimensions.

The proof first locates a factor within a bounded number of sites of the second decomposition. Comparison of logarithms on that set gives a matching. A separate perturbation argument controls the error near a matched pair.

\begin{theorem}\label{thm:balanced}
Fix a compact family \(\K\) of balanced, irreducible, prime local
moments in dimensions \(2\le d\le d_*\). Consider two independent
product models in the same matrix algebra, with all local moments
in \(\K\) and with arbitrary embeddings. Write \(C,C'\) for their
moment maps and \(\A_i,\B_j\) for their embedded factors. There are
\(c,L>0\) depending only on \(\K,d_*\) such that if
\(\eps=\|C-C'\|_{\infty\to2}<c\), the factors can be matched by
a dimension-preserving bijection \(\pi\) with
\[
 \max_i\|E_{\A_i}-E_{\B_{\pi(i)}}\|_{2\to2}\le L\eps .
\]
In particular, for \(\delta=\|\Omega-\Omega'\|_{S_1}\) in ordinary
trace norm, the bound is \(L\sqrt{2\delta}\) if \(\sqrt{2\delta}<c\).
Neither the number of sites nor any separation between distinct
nonconstant eigenvalues enters the hypotheses.
\end{theorem}

All map norms below act on complex matrices with normalized Schatten
norms. The maps \(C,C'\) and their local factors are unital, completely
positive, trace preserving
and positive semidefinite as Hilbert space operators. In particular
\(\|(C-C')x\|_\infty\le2\|x\|_\infty\). Testing against a contraction
\(y\) gives
\(\tau(y(C-C')x)=\Tr((y\otimes x)(\Omega-\Omega'))\), so
\(\|(C-C')x\|_1\le\delta\|x\|_\infty\). Using \(\|z\|_2^2\le\|z\|_\infty\|z\|_1\) gives the
trace-norm assertion once the first bound is proved.

We write \(\lesssim\) for an estimate with a constant depending only
on \(\K,d_*\). On traceless inputs every local map has \(2\to2\)
norm at most some \(0<q<1\), uniformly by compactness. Indeed a
Hermitian matrix \(x\) with \(C_i(x)=x\) has zero average variance in the preparation ensemble,
since \(\tau(x^2)-\tau(xC_i(x))\) is that variance. Almost every
state is then supported on an eigenspace of \(x\), so irreducibility
forces \(x\) to be scalar.

\subsection{Localizing a factor}

Fix a factor \(\A=\A_i\) of matrix size \(d\), with local
map \(C_0\). For a set \(F\) of sites of the second model, let
\(\B_F\) be their joint algebra and \(E_F=E_{\B_F}\).

\begin{lemma}\label{lem:bal-few}
For each \(b>0\), if \(\eps\) is sufficiently small depending on
\(b,\K,d_*\), some \(F\) of size bounded in terms of the same data
satisfies \(\|(\id-E_F)|_{\A}\|_{2\to2}\le b\).
\end{lemma}
\begin{proof}
First take a Hermitian eigenvector \(x\in\A\) of \(C_0\) with \(\|x\|_2=1\) and
eigenvalue \(\lambda\ge a>0\). Degree counts nonidentity entries in
a product basis of identity and traceless local matrices on the
\(\B\)-sites. Choose an integer \(r\ge2\) with \(q^{r+1}\le a/2\). Then the degree \(>r\) part of
\(x\) has \(2\)-norm at most \(2\sqrt d\,\eps/a\), since \(C'-\lambda\) has singular values at least \(a/2\)
on that invariant subspace, while
\(\|(C'-\lambda)x\|_2\le\eps\|x\|_\infty\le\sqrt d\,\eps\).
Indeed the degree-\(h\) part has product-map norm at most \(q^h\).

We use a product-state encoding by signs, as in the Gell-Mann
basis construction of Slote, Volberg and Zhang
\cite[proofs of Thms.~4 and~15]{svz}. Here the local dimensions may
differ. On site \(j\) of the second model, of size \(d_j\), take a Hermitian orthonormal traceless basis
\(F_{jt}\) and independent uniform signs \(\xi_{jt}\). The matrices
\[
 \sigma_j(\xi)=d_j^{-1}\Big(I+c_0\sum_t\xi_{jt} F_{jt}\Big),
 \qquad c_0=d_*^{-5/2},
\]
are states since \(c_0(d_j^2-1)\sqrt{d_j}<1\).
The real function
\(\Tr(x\bigotimes_j\sigma_j(\xi))/\sqrt d\) takes values in \([-1,1]\). Its nonzero Fourier coefficients are the product-basis
coefficients of \(x\) multiplied in degree \(h\) by
\(c_0^h/\sqrt d\), with all other Fourier coefficients zero.
Its squared Fourier tail above \(r\) is at most \(4\eps^2/a^2\).
The bounded-function theorem of Dinur, Friedgut, Kindler and
O'Donnell \cite[Thm.~1]{dfko} gives the following for any fixed
\(0<u<1\). If this tail is sufficiently small in terms of \(r,u\),
the function is within \(u\) in \(L^2\) of a function of boundedly
many signs, with bound depending only on \(r,u\) (use the squared
error parameter \(u^2\)). Let \(F\) contain exactly their sites.
By Parseval, the squared mass of the Fourier coefficients involving
sites outside \(F\) is at most \(u^2\). Reversing the rescaling
through degree \(r\) gives
\[
    \|x-E_Fx\|_2\le \sqrt d\,c_0^{-r}u+2\sqrt d\,\eps/a .
\]

To pass to the entire factor, use the images of a fixed orthonormal
Hermitian matrix basis under \(C_0\). Words in these images, including the
empty word, of length at most \(d^2-1\) span \(\A\), since stabilization
of the successive spans implies generation has stopped. Their synthesis
matrix has smallest row singular value uniformly bounded below by
compactness. The contribution
from eigenvalues below \(a\) to each image has \(2\)-norm at most
\(a\). For the remaining part use at most \(d^2\) orthonormal
Hermitian eigenvectors and the union of their sets \(F\).
Cauchy--Schwarz bounds the error for each image by
\(a+d(\sqrt d\,c_0^{-r}u+2\sqrt d\,\eps/a)\).
The images and their conditional expectations are uniformly bounded
in operator norm. The products of the expectations lie in \(\B_F\).
Telescoping products and using the uniform right inverse of the word
synthesis matrix bounds the distance of the unit ball of \(\A\)
from \(\B_F\) by a fixed multiple of this error. Choose \(a\) first,
then \(r,u\), and finally \(\eps\). No choice of a continuous
eigenbasis or separation at the threshold \(a\) is needed.
\end{proof}

\subsection{Comparing the logarithms on a finite set}

Fix \(k\) with \(d_*^2q^k\le1/2\). Use the density \(M_k\) relative
to normalized trace, so that
\(\omega(a\otimes b)=\tau(a C^k(b))\). It factors over sites. In this section \(M_i\) with a site index denotes the local version
of \(M_k\) for the fixed power \(k\). Each
local density \(M_i\) satisfies
\[
 \|M_i-I\|_\infty\le d_i\|M_i-I\|_2
 =d_i\|C_i^k-E_{\C I}\|_{\HS}\le d_i^2q^k .
\]
The middle equality follows by expanding \(M_i-I\) in a product
of two Hermitian orthonormal bases and using \eqref{eq:mk}.
Here the Hilbert--Schmidt norm of a map sums squared output norms over
an orthonormal input basis before taking the square root.
Write the local logarithm as
\[
 L_i=\log M_i=c_i I+h_i\otimes I+I\otimes h_i+J_i ,
\]
with \(h_i\) traceless and both partial traces of \(J_i\) zero.
Let \(J_i(v)=(\tau_i\otimes\id)((v\otimes I)J_i)\), using the
same letter for the tensor and its contraction. For the whole model
the corresponding map \(J\) is the orthogonal direct sum of the
local contractions on traceless single-site spaces and vanishes on
their orthogonal complement. In particular \(\|J\|_{2\to2}\lesssim1\).
Use primes for the second model.

The range of each \(J_i\) generates the local matrix algebra.
Indeed, if a unitary \(U\) commutes with that range, copy symmetry gives
\((U\otimes I)J_i(U^*\otimes I)=J_i\). Put
\(N=(U\otimes I)M_i(U^*\otimes I)\). The two densities have the
same marginals and their logarithms differ only on the first leg.
Thus \(\Tr((M_i-N)(\log M_i-\log N))=0\), forcing \(M_i=N\)
by strict monotonicity of the logarithm on eigenvalues, expanding
the trace in the two eigenbases. The first-leg slices of \(M_i\)
span \(\ran C_i^k=\ran C_i\). Hence \(U\) is scalar.

\begin{lemma}\label{lem:bal-log}
Uniformly over the choice of the root factor \(\A\),
\(\|(J-J')|_{\A}\|_{2\to2}\to0\) as \(\eps\to0\).
\end{lemma}
\begin{proof}
Take \(F\) from Lemma~\ref{lem:bal-few}, put \(s=|F|\), and let
\(Q\) be the conditional expectation onto \(\B_F^{\otimes2}\)
obtained by applying the complementary product state of \(\omega'\).
Let \(M_0,L_0\) refer to the root and \(M'_F,L'_F\) to the density
and logarithm on \(F\). We first prove
\begin{equation}\label{eq:bal-inter}
 \|[L'_F,QX]-Q[L_0,X]\|_2\le C_s\eps\|X\|_2,
 \qquad X\in\A^{\otimes2}.
\end{equation}
Telescoping powers gives
\(\|C^k-(C')^k\|_{\infty\to2}\le k\eps\).
For \(Y\in\B_F^{\otimes2}\), expand \(X,Y\) in tensor products of
orthonormal unitary bases on their two legs. The coefficient
\(\ell^1\) norms are at most \(d^2\|X\|_2\) and
\(d_*^{2s}\|Y\|_2\). Products of unitaries are unitaries, so
\[
 |(\omega-\omega')(XY)|,\ |(\omega-\omega')(YX)|
 \le k\eps d^2d_*^{2s}\|X\|_2\|Y\|_2.
\]
If \(M_0X=tXM_0\), then \(\omega(XY)=t\omega(YX)\), since \(X\)
commutes with the complementary density. The product form of \(\omega'\) gives
\[
 \omega'(XY)-t\omega'(YX)
 =\tau_F^{\otimes2}\big((M'_F QX-t(QX)M'_F)Y\big).
\]
Hence by duality
\(\|M'_F QX-t(QX)M'_F\|_2\le(1+t)k\eps d^2d_*^{2s}\|X\|_2\).
In an eigenbasis of \(M'_F\), compare \(u-tv\) with
\(\log u-\log(tv)\). The latter is bounded in modulus by
\(2^s\max(1,1/t)|u-tv|\), since \(u,v\ge2^{-s}\).
Since \([L_0,X]=(\log t)X\), the logarithmic difference is the
entrywise multiplier on \(QX\) in the left side of \eqref{eq:bal-inter}.
We have \(1/3\le t\le3\) and \((1+t)\max(1,1/t)\le4\). Orthogonally decomposing \(X\) into at most
\(d^4\) such components and using Cauchy--Schwarz on their norms
proves \eqref{eq:bal-inter} with
\(C_s=4k d_*^{4+2s}2^s\).

For \(Y\in\A^{\otimes2}\), we claim
\(\|QY-Y\|_2\lesssim b\|Y\|_2\), independently of \(s\).
This assertion only concerns the root space. In fact \(Q\) need
not be a contraction for the tracial \(2\)-norm on the whole space.
On the two copies define the state
\[
     \chi=(\tau_F\otimes\tau_F)\circ Q
          =(\tau_F\otimes\tau_F)\otimes\omega'_{F^c}
\]
after regrouping legs. Both single-copy marginals of \(\chi\) are
the ambient trace \(\tau\) by balance. Thus Schwarz for the unital
completely positive map \(Q\) gives, for arbitrary \(a,v\),
\[
   \|Q(a\otimes v)\|_2^2
    \le\chi(a^*a\otimes v^*v)\le\|a\|_2^2\|v\|_\infty^2,
\]
and similarly with legs interchanged. For unit \(2\)-norm
\(u,v\in\A\), subtract \(E_Fu\otimes E_Fv\), fixed by \(Q\).
The difference has \(2\)-norm at most \(2b\), and its image has
\(2\)-norm at most \(2\sqrt d\,b\) by the preceding estimates.
A Schmidt expansion of \(Y\) has at most \(d^2\) coefficients,
with sum at most \(d\|Y\|_2\). Hence
\[
     \|QY-Y\|_2\le 2d(1+\sqrt d)b\|Y\|_2 .
\]
In \eqref{eq:bal-inter} set \(X=x\otimes I\), so
\(QX=E_Fx\otimes I\). Contract the first leg against \(u\in\A\)
and remove the scalar on the second. The first commutator in \eqref{eq:bal-inter} contributes
\(J'([E_Fx,E_Fu])\), since the trace pairs its first leg with
\(E_Fu\), the bracket is traceless and supported on \(F\), and
the one-site field on that leg contributes only a
scalar on the second. In the second commutator the just-proved
estimate removes \(Q\) at cost \(O(b)\), using
\(\|L_0\|_\infty\le\log 2\). Cyclicity of trace gives, for
unit \(2\)-norm \(x,u\in\A\),
\[
 \|J([x,u])-J'([E_Fx,E_Fu])\|_2\lesssim b+C_s\eps .
\]
Replacing the last bracket by \([x,u]\) costs \(O(b)\), since
the operator norms of its arguments are bounded. Every traceless
\(v\in\A\) satisfies
\(2d^2v=\sum_a[F_a,[F_a,v]]\) for a normalized Hermitian
orthonormal basis. Thus we can first choose \(b\) arbitrarily small
and then \(\eps\) small for the resulting bound on \(s\).
The possibly large \(C_s\) occurs only in this qualitative limit.
\end{proof}

\subsection{Matching without a prescribed spectral gap between modes}

Let \(P_j\) project onto the traceless part of \(\B_j\), and
\(P=\sum_jP_j\). For a Hermitian orthonormal basis of \(\A\) set
\(g_a=J(F_a)\). By Lemma~\ref{lem:bal-log},
\(\eta=\max_a\|(\id-P)g_a\|_2=o(1)\) uniformly.
On the traceless part of \(\A\) the operator
\(D_0 y=\sum_a[g_a,[g_a,y]]\) has a uniform lower bound
\(\nu I>0\) by irreducibility of the slices and compactness.
Set \(y_b=D_0^{-1}g_b\). For any \(w\),
\[
 P[g_a,w]=[Pg_a,Pw]+P[(\id-P)g_a,w],
\]
since commutation with a single-site matrix preserves each exact
support space. On the range of \(P\), commutation with \(Pg_a\)
has \(2\to2\) norm at most \(2\sqrt{d_*}\|Pg_a\|_2\), by acting
separately on each site. Applying the identity twice, with
\(y_b,[g_a,y_b]\) bounded in operator norm, gives
\[
 Pg_b=\sum_a[Pg_a,[Pg_a,Py_b]]+R_b,\qquad \|R_b\|_2\lesssim\eta .
\]
Put \(z_j^2=\sum_a\|P_jg_a\|_2^2\) and
\(e_j^2=\sum_b\|P_jR_b\|_2^2\). Projecting to \(j\) shows
\(z_j\le K z_j^2+e_j\) with \(K\) any positive uniform upper bound for
\(4d_*(\sum_b\|y_b\|_2^2)^{1/2}\). Indeed the local double
commutator on \(P_jy_b\) has norm at most
\(4d_*z_j^2\|P_jy_b\|_2\) after summing over \(a\). Orthogonality
gives \(\sum_j e_j^2\le\sum_b\|R_b\|_2^2\lesssim\eta^2\).
Only the norm of the commutator acting separately on the sites
was used, so no bound on \(\|Pg_a\|_\infty\) is required.
The set \(S=\{j:z_j\ge1/(2K)\}\) has uniformly bounded size since
\(\sum_jz_j^2\lesssim1\). Outside \(S\), \(z_j\le2e_j\), hence
\(\sum_a\|g_a-E_Sg_a\|_2^2\lesssim\eta^2\).
For any unitary \(U\) commuting with \(\B_S\),
\[
 \nu\|U-E_{\A'}U\|_2^2\le\sum_a\|[g_a,U]\|_2^2\lesssim\eta^2 ,
\]
where \(\A'\) here denotes the commutant. This follows by tensoring
the bound for \(D_0\) with the identity. Averaging \(UxU^*\)
over these unitaries now gives
\(\|(\id-E_S)|_{\A}\|_{2\to2}\lesssim\eta\).

Here we used
\(\|[U,x]\|_2=\|[U-E_{\A'}U,x]\|_2
 \le 2\sqrt d\,\|x\|_2\|U-E_{\A'}U\|_2\).

We claim that some single \(\B_j\) satisfies
\(\|E_{\A}-E_{\B_j}\|_{2\to2}=o(1)\) uniformly.
Otherwise take a sequence with \(\eps\to0\) violating the claim.
Pass to a subsequence with fixed root and \(S\)-site dimensions
and convergent local maps in chosen matrix coordinates. In the
fixed algebra \(\B_S\), pass also to limits of the projections
under \(E_S\) of the root matrix units. Their errors tend to zero
in \(2\)-norm and all operator norms are bounded, so the limits
are matrix units for a unital embedded factor \(A\).
Write the fixed algebra on \(S\) as \(\mathbb M_l\) and the
limiting product map as \(C'_S\). We verify that \(C'_S\) factors
across \(A\) and \(A'\cap\mathbb M_l\), with its restriction to
\(A\) the limiting root map. At sequence index \(n\), identify
\(\mathbb M_l\) with its copy in the ambient algebra. For \(x\in A\)
let \(x_n\) have the same coordinates in the root matrix units.
Then \(\|x_n-x\|_2\to0\). For \(y\in A'\cap\mathbb M_l\) put
\(y_n=E_{\A_n'}y\), with \(\A_n'\) the full root commutant.
The matrix units almost commute with \(y\) in \(2\)-norm.
Since their number is fixed, this holds uniformly for root
unitaries. Averaging gives \(\|y_n-y\|_2\to0\).
For \(z=x,y,xy\) and \(z_n=x_n,y_n,x_ny_n\), respectively, we have
\[
 \|C_n(z_n)-C'_S(z)\|_2\le
 \|z_n-z\|_2+\eps_n\|z\|_\infty+
                 \|C'_{n,S}(z)-C'_S(z)\|_2\longrightarrow0 .
\]
All inputs and outputs are bounded in operator norm. The root map
therefore passes to the limit in its matrix coordinates.
The relations \([C_n(y_n),x_n]=0\) and
\(C_n(x_ny_n)=C_n(x_n)C_n(y_n)\) give commutant preservation
and the product rule in the limit. The restrictions are genuine
moments by taking partial traces. Lemma~\ref{lem:productirr} gives
irreducibility on \(S\). Theorem~\ref{thm:exact} and primeness
force \(A\) to equal a single factor of \(S\). If the commutant
in \(\mathbb M_l\) is scalar, \(A=\mathbb M_l\) and primeness
already forces \(|S|=1\).
Convergence of the matrix
units then gives convergence of the factor projections, a
contradiction. Orthogonal projections of different ranks are at
distance one, so these matches preserve dimensions. Exchanging the
two models gives matches in the reverse direction. For
sufficiently small \(\eps\), the nearest matches in both directions
have distances below \(1/2\) and are inverse, since distinct sites
within a list have distance one.

\subsection{A linear error bound near the matched factors}

We use an elementary smoothing estimate. There is a fixed integer
\(p\) such that \(\|(C')^p\|_{2\to4}\le1\).
Indeed take \(\theta=1/(2\sqrt{d_*})\) and \(q^p\le\theta\).
Factor \((C')^p\) into a \(2\)-norm contraction followed by the
product map multiplying degree \(h\) by \(\theta^h\).
For the latter we use the fourth-moment comparison of
M\"uller-Hermes, Stilck Fran\c{c}a and Wolf
\cite[proof of Thm.~A.1, Eq.~(55)]{msw}. Expand in local Weyl unitary bases indexed by
\(\mathbb Z_{d_j}^2\). Weyl multiplication adds indices up to phase,
so taking absolute values in \(\tau(x^*xx^*x)\) bounds it by the
fourth moment of the classical Fourier series on the dual product
group with absolute coefficients. The second moments agree.
For one classical site write the function as \(a+g\), with \(g\)
centered and \(b=\|g\|_2\). Since \(\|g\|_\infty\le d_*b\),
\[
 \E|a+\theta g|^4\le |a|^4+8\theta^2|a|^2b^2+
 3\theta^4d_*^2b^4\le (|a|^2+b^2)^2 .
\]
For the cubic term use
\(4\theta^3|a|\E|g|^3
 \le 2\theta^2|a|^2b^2+2\theta^4\E|g|^4\),
and bound \(\E|g|^4\le d_*^2 b^4\).
For two classical blocks, apply the bound on the first block,
use \(\|f\|_{L_y^4(L_x^2)}\le\|f\|_{L_x^2(L_y^4)}\) by Minkowski,
then apply the bound on the second block. Induction proves the
product estimate.

Fix a matched pair \(\A,\B\) and write \(E=E_{\B}\),
\(C'=B\otimes R\) with \(B\) acting on \(\B\).
By the preceding step the two projections have equal rank and
\(\A\) is the graph of a star-preserving map \(T:\B\to\B^\perp\)
with \(t=\|T\|_{2\to2}=o(1)\). Indeed \(E|_\A\) is injective
with smallest singular value at least
\((1-\|E_\A-E\|_{2\to2}^2)^{1/2}\), and it is onto by equal rank.
The graph map is \(T=(\id-E)(E|_\A)^{-1}\). Write \(F=\id+T\).
For \(\|x\|_2\le1\), \(Fx,Tx\) have uniformly bounded operator
norm since \(Fx\in\A\). Applying \(TE-(\id-E)\) to \(CFx\in\A\) gives zero. Thus
\[
 TB-C'T=(TE-(\id-E))(C'-C)F,\qquad
 \|TB-C'T\|_{2\to2}\lesssim\eps .
\]
Consequently \(TB^p x=(C')^pTx+O_2(\eps)\), where the subscript
denotes a \(2\)-norm bound. The remainder is the difference of \(TB^p x\) and
\((C')^pTx\), both uniformly bounded in operator norm. It therefore has \(4\)-norm \(O(\sqrt\eps)\). Smoothing yields
\(\|TB^p x\|_4\lesssim t+\sqrt\eps\).

This estimate extends to \(\|T\|_{2\to4}\lesssim t+\sqrt\eps\).
Use as generators \(X_a=B^p(W_a)\) for a local Weyl basis.
Since \(\ran B^p=\ran B\), their words of length at most \(d^2-1\)
span uniformly as in Lemma~\ref{lem:bal-few}. Replace each word
by \(E(FX_{a_1}\cdots FX_{a_m})\). These perturbed words still
span uniformly, since telescoping bounds the changes by \(O(t)\)
in \(2\)-norm. Applying \(T\) to a perturbed word gives
\((\id-E)(FX_{a_1}\cdots FX_{a_m}-X_{a_1}\cdots X_{a_m})\),
because the first product lies in the graph. Telescoping in
\(4\)-norm proves the assertion.

For \(2\)-norm unit inputs the product \(Fx\,Fy\) lies in the graph,
and \(E(Fx\,Fy)=xy+E(T(x)T(y))\) by bimodularity. H\"older's
inequality gives \(\|T(x)T(y)\|_2\lesssim t^2+\eps\), hence
\[
 T(xy)-xT(y)-T(x)y=(\id-E-TE)(T(x)T(y))=O_2(t^2+\eps).
\]
With normalized Haar measure put \(G=\int T(U)U^*\,dU\) on the
unitaries of \(\B\). Applying the last estimate to \(VU\) and
integrating gives \(T(V)=[G,V]+O_2(t^2+\eps)\). The same error
holds on the \(2\)-norm unit ball by a local unitary basis expansion.
Taking the star-preserving part replaces \(G\) by \((G-G^*)/2\).
Thus \(T(x)=i[K,x]+O_2(t^2+\eps)\) with \(K=K^*\). We have
\(EK=0\) by bimodularity, and may subtract \(E_{\B'}K\) without changing the
commutator or the condition \(EK=0\), since
\(EE_{\B'}K=\tau(K)I=0\).

Expand \(K=\sum_b K_b\otimes Y_b\) in an orthonormal traceless
Hermitian eigenbasis of the complementary map \(R\), with
eigenvalues \(0\le\lambda_b\le q\). Each \(K_b\) is traceless.
Writing \(D_b(x)=i[K_b,x]\), the intertwining estimate yields
\[
 \sum_b\|\lambda_b B D_b-D_b B\|_{\HS}^2
 \lesssim(t^2+\eps)^2 .
\]
Here Parseval is applied to each input basis element of \(\B\)
and the sum has only \(d^2\) such inputs, regardless of the
complement size. Each norm on the left is at least
\((1-q)\|D_b B\|_{\HS}\), since \(B\) is self-adjoint and
\(D_b\) skew-adjoint. In fact
\(\|BD_b\|_{\HS}=\|D_bB\|_{\HS}\) by taking adjoints.
On the compact set of local maps and traceless Hermitian \(K_b\)
of unit \(2\)-norm, \(\|D_b B\|_{\HS}\) has positive minimum. A zero would imply commutation with the generating range of \(B\).
By homogeneity and \(\|[K,x]\|_2\le2\sqrt d\,\|K\|_2\|x\|_2\)
for \(x\in\B\), we obtain
\(\|K\|_2\lesssim t^2+\eps\) and \(t\lesssim t^2+\eps\).
Absorbing the quadratic term gives \(t\lesssim\eps\).
For a unit vector in the graph its complementary component has norm
at most \(t\), and a unit vector \(x\in\B\) lies within \(t\) of
\(Fx\). Since \(E_\A-E=(I-E)E_\A-E(I-E_\A)\), the projection
distance is at most \(2t\). This proves Theorem~\ref{thm:balanced}.
\qed

\section{Relative error for arbitrary local means}\label{sec:relative}

For general means the two densities in the marginal argument of
Section~\ref{sec:balanced} need no longer have the same marginals.
We use the one-site field in the logarithm to conjugate the
two-copy interaction slices.

\begin{theorem}\label{thm:relative}
Let \(\K\) be a compact family of irreducible prime local moments
in dimensions \(2\le d\le d_*\), with arbitrary means. Fix an odd
\(k\ge d_*\). For two independent product models with local moments
in this family and arbitrary embeddings in the same matrix algebra,
put
\[
 e=\|\log M_k-\log M'_k\|_\infty,\qquad
 r=\|M_k^{-1/2}(M'_k-M_k)M_k^{-1/2}\|_\infty .
\]
There are \(c,K>0\), depending only on \(\K,d_*,k\), such that
if \(e<c\), a dimension-preserving bijection \(\pi\) satisfies
\[
 \max_i\|E_{\A_i}-E_{\B_{\pi(i)}}\|_{2\to2}\le K e .
\]
The bound is \(2Kr\) for \(r<\min(1/2,c/2)\). If
\((1-\eps)\Omega\le\Omega'\le(1+\eps)\Omega\), it is
\(2Kk\eps\) for \(\eps<\min(1/2,c/(2k))\).
\end{theorem}

\begin{proof}
The matrices \(M_k,M'_k\) are positive definite by
Lemma~\ref{lem:pd}. Their normalized traces need not be one.
In particular the proof uses the order on the actual matrices from
\eqref{eq:mk}, without renormalizing. For \(r<1\), operator monotonicity of the
logarithm applied to
\((1-r)M_k\le M'_k\le(1+r)M_k\) gives \(e\le-\log(1-r)\).
For the assertion about \(\Omega\), take the alternating product
\(\Omega\otimes\overline\Omega\otimes\Omega\otimes\cdots\otimes\Omega\)
of \(k\) terms. Contract the adjacent legs of successive terms
against the unnormalized vector \(\sum_a |a\rangle\otimes|a\rangle\)
on both sides. Denoting this vector by \(\Phi\), the identity
\(\langle\Phi|(\sigma\otimes\overline{\rho})|\Phi\rangle
=\Tr(\sigma\rho)\) holds for Hermitian \(\sigma,\rho\). The same
value is obtained when the other matrix is conjugated. Thus
each internal link gives the overlap in \eqref{eq:chain}, and both outside legs are
unconjugated. The resulting matrix is \(M_k/D^{k+1}\) in ambient
dimension \(D\). Tensoring and compressing the assumed inequalities
gives \((1-\eps)^k M_k\le M'_k\le(1+\eps)^k M_k\), hence
\(e\le-k\log(1-\eps)\).
Both asserted comparisons now follow from
\(-\log(1-x)\le2x\) for \(0\le x\le1/2\).

\emph{Generators.}
Write \(\log M_k=c_0I+h\otimes I+I\otimes h+J\) as before, and set
\[
 R_t(v)=\exp(ith)J(v)\exp(-ith).
\]
Since \(h\) is a sum of one-site terms, \(R_t\) is the orthogonal
direct sum of its local maps, extended by zero off the traceless
one-site spaces. Its \(2\to2\) norm is uniformly bounded by
compactness. By normalized partial traces, \(\|h-h'\|_\infty\le2e\)
and
\[
  J-J'=(\id-E_{\C I})^{\otimes2}(\log M_k-\log M'_k),
          \qquad \|J-J'\|_\infty\le4e
\]
for the tensors, by expanding the four terms. For contractions,
the induced \(2\to2\) norm is at most the map Hilbert--Schmidt
norm, which is the normalized tensor \(2\)-norm. Also
\(\|\exp(ith)-\exp(ith')\|_\infty\le |t|\|h-h'\|_\infty\) by
integrating the difference. Consequently
\[
 \|R_t-R'_t\|_{2\to2}
 \le 4e+4|t|e\|J'\|_{2\to2}\lesssim (1+|t|)e .
\]
Here \(\|J'\|_{2\to2}\) is the norm of the direct sum of local
contractions. The constants may depend on \(\K,d_*,k\).

On each site the Lie algebra generated by all the ranges of \(R_t\)
is an ideal of \(\g=\Lie(h,\ran J)\) in local notation. It is
invariant under conjugation by \(\exp(ith)\), and the quotient is
generated by \(h\) alone. Semisimplicity forces this ideal to be
all of \(\g\). A common finite set of times suffices. Take
\(t=0,\alpha,\ldots,(d_*^2-1)\alpha\), where \(\alpha>0\) is so
small that the local eigenvalue differences of \(h\) lie in
\((-\pi/\alpha,\pi/\alpha)\). In a local eigenbasis the Vandermonde
matrix on the distinct phases separates all frequency components.
This gives the same complex span, hence the same real span on
Hermitian matrices by taking Hermitian parts. Repeated frequencies
are combined. We only use the span at each fixed local moment, so a
uniform bound on the inverse Vandermonde matrices is unnecessary.

\emph{A nonvanishing overlap.}
Fix a root \(\A_i\), write \(A\) for its traceless Hermitian part
and \(B_j\) for the corresponding spaces in the other model.
Let \(g_a\) list the images under these finitely many \(R_t\) of
an orthonormal basis of \(A\). Their joint commutant on the root is
scalar. In each dimension use a fixed orthonormal basis in local
coordinates. The generators vary continuously in the moment, since
Lemma~\ref{lem:pd} and compactness keep the local logarithms bounded.
Thus \(\sum_a[g_a,[g_a,\cdot]]\ge\nu I\) on \(A\) for
some uniform \(\nu>0\). Write \(P_j\) for projection onto \(B_j\)
and \(P=\sum_jP_j\). We have \(\|(\id-P)g_a\|_2\lesssim e\).
The double commutator estimate in Section~\ref{sec:balanced}
only used this leakage bound, the lower bound \(\nu\), and uniform
bounds on the number and norms of the generators. It gives
\begin{equation}\label{eq:rel-concentration}
 z_j=\Big(\sum_a\|P_jg_a\|_2^2\Big)^{1/2}
 \le K_0 z_j^2+e_j,\qquad \sum_j e_j^2\lesssim e^2 .
\end{equation}
The scalar-commutant property and compactness give a positive
uniform lower bound for \(\sum_a\|g_a\|_2^2\).
By the leakage estimate this sum equals
\(\sum_j z_j^2+O(e^2)\). If every \(z_j<1/(2K_0)\), the latter
sum is at most \(4\sum_j e_j^2\), a contradiction for small \(e\).

\emph{Rigidity of the overlap.}
Take any sequence with \(e\to0\) and choose such a pair of sites.
In local coordinates take a subsequence along which the two
dimensions are fixed, their local moments converge in \(\K\), and
the contractions \(P_j|_A\) converge to \(S:A\to B\) between the
limiting traceless spaces. With the normalized trace inner products the reverse projections
are the adjoints in these coordinates, so they converge to \(S^*\).
All statements about the Lie algebras below concern the limiting
moments. We require no continuity of the dimension of a Lie algebra. Write \(R_t^A,R_t^B\) for the limiting local maps.
Writing \(S_n=P_j|_{A_n}\) in these coordinates, we have
\(S_nR_t^{A_n}-R_t^{B_n}S_n=P_j(R_t-R'_t)|_{A_n}\).
The reverse identity follows by exchanging the two models, with
no self-adjointness assumption on \(R_t\). The estimate for \(R_t-R'_t\) gives
\[
 S R_t^A=R_t^B S,\qquad S^* R_t^B=R_t^A S^* .
\]
Furthermore \(S:\g_A\to\g_B\) and \(S^*:\g_B\to\g_A\) are Lie
homomorphisms. Indeed the displayed relations send each generating
range into its counterpart. For a root generator \(g_a\) and any
bounded root matrix \(w\), using complexified projections,
\[
 P_j[g_a,w]-[P_jg_a,P_jw]=P_j[(\id-P)g_a,w]=O_2(e).
\]
Passing to the limit gives bracket preservation for each generator
paired with any limiting root input \(w\). The set of
\(g\in\g_A\) for which \(Sg\in\g_B\) and
\(S(i[g,w])=i[Sg,Sw]\) for every \(w\in\g_A\) is closed under
the Lie bracket by Jacobi, so it contains all of \(\g_A\). The
reverse direction uses the generators of the other site.

Restrict \(T=S^*S\) to \(\g_A\). It is a positive self-adjoint Lie
endomorphism. Its kernel is an ideal, and its image is the orthogonal
complement of its kernel by self-adjointness. Invariance of the trace
inner product makes this complement an ideal too. The restriction
of \(T\) to its image is an automorphism. It preserves the negative
Killing form of that compact semisimple ideal, a positive definite
inner product. Hence its eigenvalues have modulus one, and positivity
in the trace inner product makes them all one. Thus \(T\) is an
orthogonal projection on \(\g_A\).
The choice of \(j\) gives \(\sum_a\|Sg_a\|_2^2\ge1/(4K_0^2)\)
for the limiting generators, so the image is nonzero. The two
intertwining identities imply that \(T\) commutes with \(R_0^A=J_A\).
As \(J_A\) belongs to \(\g_A\otimes\g_A\), its blocks between
the image and kernel vanish.
If the kernel were nonzero, the two groups of simple ideals would
give an independent splitting by Theorem~\ref{thm:exact}, contrary
to primeness. Thus \(T=I\) on \(\g_A\). Since \(S\) maps \(\g_A\) nontrivially
into \(\g_B\), \(S^*\) is nonzero on \(\g_B\). The same proof
gives \(SS^*=I\) on \(\g_B\).

For each sequence of root generators converging in local
coordinates to \(g_a\),
\[
 \|(\id-P_j)g_{n,a}\|_2^2
      \longrightarrow \|g_a\|_2^2-\|Sg_a\|_2^2=0 .
\]
The reverse conclusion holds as well. The limiting generators have
scalar commutant, so finitely many of their words, including the
empty word, form a basis of the full local matrix algebra. In the
sequence the same words have uniformly bounded coordinate inverses
for large \(n\). Each generator and its conditional expectation on
the opposite site have bounded operator norm. Telescoping the chosen
products therefore places the entire local \(2\)-norm unit ball
within \(o(1)\) of the opposite factor in both directions. The
identity \(E-F=(I-F)E-F(I-E)\) for orthogonal projections converts
these two bounds to convergence of the factor projections.
This holds uniformly as \(e\to0\), since a violating sequence
would admit exactly the subsequence just considered. Reversing
the choice of root gives the required bijection for small \(e\).

\emph{Linear bound.}
For \(j\ne\pi(i)\) we have \(P_jE_{\B_{\pi(i)}}=0\), so
\(z_j^2\le\|E_{\A_i}-E_{\B_{\pi(i)}}\|_{2\to2}^2\sum_a\|g_a\|_2^2\).
All such \(z_j\) are now uniformly below
\(1/(2K_0)\). By \eqref{eq:rel-concentration} their squared sum is
\(O(e^2)\). Together with the leakage bound this places each \(g_a\)
within \(O(e)\) of the matched site. Applying the commutant averaging
argument of Section~\ref{sec:balanced} with the same \(\nu\) gives
\(\|(\id-E_{\B_{\pi(i)}})|_{\A_i}\|_{2\to2}\lesssim e\).
The reverse estimate proves the result.
\end{proof}

\section{Two obstructions to uniform recovery}\label{sec:limits}

Compactness within the identifiable class has content even in fixed dimension. Balance also plays a separate role in the choice of metric.

\begin{example}[Approaching an independent splitting]\label{ex:split}
Let $H_d(x)=(x+\Tr(x)I)/(d+1)$ be the moment map of Haar pure states in dimension $d$. In dimension four take
\[
 B_\eta=(1-\eta)(H_2\otimes H_2)+\eta H_4,\qquad 0<\eta<1 .
\]
This mixture is balanced and has full range. Its two nonconstant eigenvalues are
$a=(1-\eta)/3+\eta/5$ and $b=(1-\eta)/9+\eta/5$, with $a>b$ and $b-a^2=4\eta(10-\eta)/225>0$. Any independent splitting would be into two qubits. Their maps would be balanced, of full rank and with nonconstant eigenvalues below one. Those eigenvalues must belong to $\{a,b\}$. The value $b$ on either site would produce an even smaller product eigenvalue. Hence both sites have only $a$ off the identity and $b=a^2$, a contradiction.

On four underlying qubits group the sites as $(12)(34)$ in one model and $(13)(24)$ in another, using $B_\eta$ on each pair. As $\eta\to0$ both moments approach the same fourfold product, with trace error $O(\eta)$. The factor distance is one, as a two-site Pauli string on $(12)$ is orthogonal to both candidate sites. Thus even a uniform positive lower bound on the eigenvalues of the local moment maps does not replace separation from splittings.
\end{example}

\begin{proposition}[A fixed biased source]\label{prop:bias}
There is one fixed irreducible prime qubit source such that, for arbitrarily large $N$, two embeddings of its $N$-fold product satisfy
\[
 \dfac=1,\qquad \delta\le4(\sqrt3/2)^{(N-1)/2}.
\]
\end{proposition}
\begin{proof}
Use the two equally probable full-rank states
$\rho_\pm=(I+Z/2\pm X/2)/2$. They do not commute. The mean is $\diag(3/4,1/4)$. Let $m=N-1$ be odd and let $Q$ select computational strings on the last $m$ sites with a strict majority of ones. Then $\tau(Q)=1/2$, while the mass $p$ of this event under the product mean is at most $(\sqrt3/2)^m$ by applying Markov's inequality to $3^{\#\text{ones}}$. The unitary $U=I\otimes(I-Q)+X\otimes Q$ sends $Z_1$ to $Z\otimes(I-2Q)$, orthogonal to every old one-site space, proving the distance claim.

For $W=U\otimes U$, $\Tr(\Omega W)=\E(\Tr(\rho U))^2\ge(1-p)^2$ by scalar Jensen, since $U$ is Hermitian and
$\Tr((\E\rho)U)=1-p$. Applying $W$ to one leg of a purification and taking a partial trace gives
$\|\Omega-W\Omega W^*\|_{S_1}\le2\sqrt{1-|\Tr(\Omega W)|^2}\le4\sqrt p$.
\end{proof}

In this example the controlling subspace has half the ambient dimension but exponentially small probability under the source. Small trace error cannot imply the relative bounds of
Theorem~\ref{thm:relative} uniformly. In particular the two-sided
order comparison of $\Omega$ and $\Omega'$ with $\eps<1$ requires
identical supports. The auxiliary errors $e,r$ alone do not.
For instance, mix a Haar pure qubit source with the fixed state
$I/2$ with probability $\lambda>0$. The original two-copy moment
has rank three, whereas the mixture has rank four. For each fixed
odd $k\ge3$, the auxiliary matrices converge to the original
positive definite $M_k$ as $\lambda\downarrow0$, so $e,r\to0$.

\section{Independent qubit two-designs}\label{sec:six}

At one site choose one of the six eigenstates of $X,Y,Z$ with equal probabilities. Its two-copy moment is $(I+F)/6$, where $F$ exchanges the two copies. The same identity holds for the uniform tetrahedron, Haar pure states and every weighted complex projective two-design on a qubit \cite{scott}. It follows either by averaging the Bloch vectors and their outer products, or by unitary invariance for the Haar case. The corresponding map $C$ is the measure-and-prepare map with eigenvalue $1/3$ off the identity, also used for a different optimization in \cite[Prop.~71.7]{QR}. All formulas in this section depend only on that moment.

For $n$ sites put
\[
 P_n=\bigotimes_{j=1}^n\frac{I+S_j}{2},\qquad
 \Omega_n=3^{-n}P_n,
\]
\[
 \Psi_n(A)=P_n(A\otimes I)P_n\big|_{\ran P_n},\qquad
 F_n(A)=\tau_{3^n}\sqrt{\Psi_n(A)}\quad(A\ge0).
\]
Here $S_j$ exchanges the two copies of site $j$. The empty tensor product gives $F_0(a)=\sqrt a$ for a nonnegative scalar. Use normalized traces on input and output. The map $\Psi_n$ is unital and preserves these traces. We compare $\Omega_N$ with $(U\otimes U)\Omega_N(U\otimes U)^*$ for arbitrary $U$.
Let $\delta(U)$ and $\dfac(U)$ be the errors in \eqref{eq:metric}
for these models, whose factors are $\A_i$ and $U\A_iU^*$.
We often suppress $U$. Define
\[
 L_N=\sup_{U:\,\delta(U)>0}\frac{\dfac(U)}{\delta(U)},\qquad
 \alpha_*=\sup\{\alpha>0:\ \exists C_\alpha<\infty,\ 
                  \dfac\le C_\alpha\delta^\alpha\ \text{for all }N,U\}.
\]
For projections $Q$ put $p_Q=\tau_{2^m}(Q)$ and define
\begin{equation}\label{eq:beta}
 \beta_*=\sup_{\substack{m\ge1,\ Q=Q^*=Q^2\\0<p_Q<1}}
            \frac{\log F_m(Q)}{\log p_Q},\qquad
 b_0=\frac{1+1/\sqrt2}{3},\qquad
 \beta_0=-\log_2 b_0,\qquad q_0=\frac1{2\beta_0}.
\end{equation}
Since $0\le\Psi_m(Q)\le I$, we have $p_Q\le F_m(Q)\le\sqrt{p_Q}$. In particular $\beta_*$ is the least $\beta$ for which $F_m(Q)\ge p_Q^\beta$ for all projections.

\begin{theorem}[Two stability scales]\label{thm:rates}
There exist positive numerical constants $c,C$ such that for every $N\ge2$,
\begin{equation}\label{eq:lip}
 c\left(\frac3{1+\sqrt2}\right)^{N-1}
 \le L_N\le
 C\left(\frac3{1+\sqrt2}\right)^{N-1}.
\end{equation}
The lower bound holds even when the supremum is restricted to arbitrarily small positive data errors. Moreover
\begin{equation}\label{eq:exponent}
 \beta_*=\beta_0,\qquad \alpha_*=\frac1{2\beta_*}=q_0=0.6146967620\ldots,\qquad
 \dfac\le C\delta^{\alpha_*}.
\end{equation}
\end{theorem}

We first extract a one-leg compression from an error in the two-copy matrix. Then we show that controlled rotations give the reverse bound at the level of the optimal exponent.

\subsection{Leakage from the symmetric subspace}

For a rectangular matrix $T$ use $|T|_{p,r}=(\Tr|T|^p/r)^{1/p}$. The denominator here will always be the rank of the input projection. Write $\mathcal D_\lambda(a)=\lambda a+(1-\lambda)\tau_2(a)I$. Write $\Psi_n^*$ for the adjoint under the normalized
Hilbert--Schmidt inner products on the input and output.
Two useful identities are
\begin{equation}\label{eq:depol}
 C=\mathcal D_{1/3}^{\otimes n},\qquad
 \Psi_n^*\Psi_n=\mathcal D_{2/3}^{\otimes n}.
\end{equation}
For the second, the compression of $Z\otimes I$ has eigenvalues $1,0,-1$ on the symmetric square. Covariance and the normalized trace give the assertion on all Pauli directions, and tensoring proves the formula.

\begin{lemma}\label{lem:oneleg}
For Hermitian $B$ on $m$ qubits with $\tau(B)=0$, set $P=P_m$, $r=3^m$, $K=(I-P)(B\otimes I)P$. Then
\[
                  F_m(B^2)\le4|K|_{1,r}.
\]
\end{lemma}
\begin{proof}
Let $S$ exchange the entire copies, so $SP=P$, and let $D_B=B\otimes I-I\otimes B$. We have $D_BP=(I-S)K$. Testing against $\operatorname{sgn}(D_B)$ gives
\[
 2|K|_{1,r}\ge |D_BP|_{1,r}\ge \Tr(P|D_B|)/r.
\]
For $Q_t=\mathbf1_{(t,\infty)}(B)$ set $p_t=\tau(Q_t)$. Integrate the identity
$|u-v|=\int_\R|\mathbf1_{u>t}-\mathbf1_{v>t}|\,dt$
in the joint eigenbasis of $B\otimes I$ and $I\otimes B$. By \eqref{eq:depol},
\begin{align*}
 \Tr(P|D_B|)/r
 &=2\int_\R (p_t-\tau(Q_t C(Q_t)))\,dt\\
 &\ge \frac43\int_\R p_t(1-p_t)\,dt
 =\frac23(\tau\otimes\tau)|D_B|
 \ge\frac23\|B\|_1 .
\end{align*}
The first inequality uses the upper eigenvalue $1/3$ on the traceless space, and the last is scalar Jensen with $\tau(B)=0$. Hence $\|B\|_1\le3|K|_{1,r}$. The two parts of $(B\otimes I)P$ on and off the range of $P$ give
\[
 F_m(B^2)=|(B\otimes I)P|_{1,r}
 \le |K|_{1,r}+\|\Psi_m(B)\|_1
 \le |K|_{1,r}+\|B\|_1 .
\]
The last step uses positivity and preservation of normalized trace.
\end{proof}

The first step of the next lemma is related to the quantum
Friedgut--Kalai--Naor theorem for a single Hermitian unitary
\cite[Sec.~9]{mo}, \cite[Thm.~6.2]{bgx}. Using the full Pauli
triple gives an explicit matching threshold. The trace norm
estimate that follows the matching will give the sharp exponent.

\begin{lemma}[Reduction to the remaining sites]\label{lem:reduce}
Let $P_j$ be the orthogonal projection onto the traceless part of
old site $j$. If $\delta<1/54$, each new qubit has a unique old site
$j$ with $\|P_j W\|_2>3/4$ for every traceless Hermitian $W$ of
unit $2$-norm on that qubit. This assignment is a bijection.
For each such $W$, writing $\A$ for the matched old site, there
are three traceless Hermitian matrices $B_a$ on the $m=N-1$
remaining old sites such that
\[
 \|W-E_\A W\|_2^2\le4\sum_{a=1}^3\|B_a\|_2^2,\qquad
 \|B_a\|_\infty\le2,\qquad F_m(B_a^2)\le24\delta .
\]
\end{lemma}
\begin{proof}
Let $P_{\rm loc}$ be projection onto the old traceless one-site sum. For each $W$, $W^2=I$ and $C'(W)=W/3$. Testing the data on $W\otimes W$, and using $1/9$ as the upper eigenvalue of $C$ on degrees at least two, yields
$\|W-P_{\rm loc}W\|_2^2\le9\delta/2=:\eta^2$.
Complete $W$ to an oriented new Pauli triple $W,V,T$ and put $A=P_{\rm loc}W$, $B=P_{\rm loc}V$. With $t(x,y,z)=\tau(z[x,y]/(2i))$, cyclicity gives
\[
 t(A,B,T)\ge1-3\eta^2 .
\]
Indeed, writing $W_\perp=W-A$ and $V_\perp=V-B$, we have
\[
 t(A,B,T)=1-\|W_\perp\|_2^2-\|V_\perp\|_2^2+
              t(W_\perp,V_\perp,T).
\]
The last term has modulus at most
$\|W_\perp\|_2\|V_\perp\|_2\le\eta^2$ since $T$ is unitary. Only brackets on a common old site contribute. The Pauli cross product and Cauchy--Schwarz give
\[
 t(A,B,T)\le\sum_j\|P_jW\|_2\|P_jV\|_2\|P_jT\|_2
       \le\max_j\|P_jW\|_2 .
\]
This maximum exceeds $3/4$ for the stated errors. Its site is unique and constant on the connected sphere of new directions. Two new sites cannot choose the same old site, by summing squared projections of their six orthonormal axes onto a space of dimension three. This gives a bijection.

Choose axes on the matched site so that $E_\A W=a Z$ with $a>3/4$, and write
\[
 W=I\otimes B_0+X\otimes B_1+Y\otimes B_2+Z\otimes(aI+B_3).
\]
All $B_j$ are traceless, and each uncentered coefficient has operator norm at most one by partial trace. The two diagonal blocks of $-I\le W\le I$ imply $\pm B_0\le H=(1-a)I-B_3$. Hence $\tau(B_0^2)\le\tau(H^2)$ by tracing $(H-B_0)(H+B_0)$. Since $(1-a)^2\le(1-a^2)/2$, the identity $1-a^2=\sum_{j=0}^3\|B_j\|_2^2$ proves the first bound.

For a Hermitian $w$ define $\mathcal L(w)=(I-P_N)(w\otimes I+I\otimes w)P_N$.
The sum in parentheses for $W$ commutes with the new projection $P'_N$. Its commutator with $P_N$ has trace norm at most $4\|P_N-P'_N\|_{S_1}$. The two off-diagonal blocks of that commutator have identical singular values, so $|\mathcal L(W)|_{1,3^N}\le2\delta$. Signed averages over conjugation by $I,X,Y,Z$ on the matched site isolate each Pauli coefficient. These conjugations preserve the norm bound by covariance. Removing the scalar $a$ in the third coefficient contributes zero leakage. By rotation it therefore suffices to treat $w=Z\otimes B_j$.

Put $P=P_m$, $r=3^m$ and $K=(I-P)(B_j\otimes I)P$. Let $S$ be the swap of the remaining copies. The block from $|00\rangle$ to $|00\rangle$ on the matched pair is $(I+S)K$. The block from $(|01\rangle+|10\rangle)/\sqrt2$ to $(|01\rangle-|10\rangle)/\sqrt2$ is $(I-S)K$. Each block has $|\cdot|_{1,r}$ at most $6\delta$, because $3^N=3r$. Taking their half sum and applying Lemma~\ref{lem:oneleg} proves the last bound.
\end{proof}

\subsection{A family of controlled rotations}

For a projection $Q$ on $m=N-1$ qubits with $p=\tau(Q)$ define
\[
 U_s=I\otimes(I-Q)+\exp(isX)\otimes Q,\qquad 0<s\le\pi/2.
\]
Conjugating $Z$ on the first site gives a new Pauli direction with projection onto the first old site of squared norm $1-4p(1-p)\sin^2s$ and zero projection onto any other single site. Moreover
\begin{equation}\label{eq:control}
 \dfac\ge 2\sin s\,\sqrt{p(1-p)},\qquad
 \delta\le8\sin(s/2) F_m(Q).
\end{equation}
For the second bound put $W=U_s\otimes U_s$. The numerator of $\delta$ is $\|P_N-WP_NW^*\|_{S_1}\le2\|(W-I)P_N\|_{S_1}$. Expand $W-I=(U_s-I)\otimes U_s+I\otimes(U_s-I)$. Each term after multiplication by $P_N$ has normalized trace norm $2\sin(s/2) F_m(Q)$, since $|U_s-I|=2\sin(s/2)I\otimes Q$.

For $0<p<1$ the data error is strictly positive. Indeed, with
$W=U_s(Z\otimes I)U_s^*$ the test on $W\otimes W$ at the start
of the proof of Lemma~\ref{lem:reduce} gives, without a smallness
assumption,
\[
 \delta\ge\tfrac29\|W-P_{\rm loc}W\|_2^2
        =\tfrac89 p(1-p)\sin^2s .
\]
For such $p$, if a uniform exponent $\alpha$ works, apply \eqref{eq:control} at $s=\pi/2$ to $Q^{\otimes l}$, use multiplicativity of $F$, take $l$th roots and let $l\to\infty$. This gives $\sqrt p\le F_m(Q)^\alpha$, hence $\alpha\le1/(2\beta_*)$. For $Q=|0^m\rangle\langle0^m|$ one has $p=2^{-m}$ and $F_m(Q)=b_0^m$, since the one-site compression has eigenvalues $1,1/2,0$. This proves $\beta_*\ge\beta_0$. Sending $s$ to zero for the same projection, and using $\sin(s)/\sin(s/2)\to2$, proves the lower bound in \eqref{eq:lip}.

\subsection{Proof of the sharp stability bounds}

\begin{proof}[Proof of Theorem~\ref{thm:rates}]
We use Theorem~\ref{thm:sharp}, proved independently in
Section~\ref{sec:endpoint}. It says
\[
 F_m(A)\ge\big[\tau(A^{q_0})\big]^{\beta_0}\quad(A\ge0).
\]
For $A=Q$ a projection this gives $F_m(Q)\ge p_Q^{\beta_0}$.
The product projection in \eqref{eq:control} attains equality,
so $\beta_*=\beta_0$ and the claimed restrictions on the exponent
and on $L_N$ follow from the preceding subsection.

Take $\delta<1/54$ and the coefficients of Lemma~\ref{lem:reduce}.
Applied to $A=B_a^2$ the inequality gives
\[
 \|B_a\|_{2q_0}\le F_m(B_a^2)\le24\delta,\qquad
 \|B_a\|_2\le 2^{1-q_0}(24\delta)^{q_0}
\]
by $\|B_a\|_\infty\le2$. Also, monotonicity of \emph{unnormalized}
Schatten norms gives the independent estimate
\[
 24\delta\ge b_0^m(\Tr |B_a|^{2q_0})^{1/(2q_0)}
             \ge (\sqrt2\,b_0)^m\|B_a\|_2 .
\]
For two orthogonal projections of the same rank the operator norm of their difference
is the largest distance of a unit vector in the first range from the
second, by the principal angle decomposition. Here one can take
Hermitian traceless directions since the projections preserve adjoints
and agree on the identity. Taking the supremum over $W$ in
Lemma~\ref{lem:reduce} therefore gives
\[
 \dfac\le 2\sqrt3\,\min\big\{
        2^{1-q_0}(24\delta)^{q_0},\,24(\sqrt2\,b_0)^{-m}\delta\big\}.
\]
For larger errors use $\dfac\le1$. Since
$(\sqrt2\,b_0)^{-1}=3/(1+\sqrt2)$, one may use $C=48\sqrt3$
in both bounds. In the small-angle lower bound from
\eqref{eq:control} the coefficient is
$\tfrac12\sqrt{1-2^{-m}}\ge 1/(2\sqrt2)$.
Thus $c=1/(2\sqrt2)$ works in \eqref{eq:lip}. This proves the
claimed endpoint, including its attainment.
\end{proof}

\subsection{The whole modulus of continuity}

\begin{corollary}\label{prop:modulus}
For $N\ge2$, $m=N-1$ and $t>0$, let $\omega_N(t)$ be the supremum of
$\dfac$ over embeddings with $\delta\le t$. Put
\[
     R_m(t)=\min\left\{1,\ t^{q_0},\
                   \left(\frac3{1+\sqrt2}\right)^m t\right\}.
\]
Then
\[
       \frac{R_m(t)}{4\sqrt2}\le\omega_N(t)\le48\sqrt3\, R_m(t).
\]
The lower bound uses only rotations controlled by product projections.
\end{corollary}
\begin{proof}
The upper bound follows from Theorem~\ref{thm:rates} and $\dfac\le1$.
Fix the first $k$ of the $m$ controlling qubits in state $|0\rangle$
and leave the others free, with $1\le k\le m$. The corresponding
projection $Q$ has $p_Q=2^{-k}$ and $F_m(Q)=b_0^k$.
Use $s=\min\{1,t/(4b_0^k)\}$ in \eqref{eq:control}. Then $\delta\le t$,
and $\sin s\ge s\sin 1$ and $p_Q\le1/2$ give
\[
       \omega_N(t)\ge\tfrac14\,2^{-k/2}\min\{1,t/b_0^k\}.
\]
For $t\le b_0^m$ take $k=m$. For $b_0^m<t<b_0$ choose the least
$k$ such that $b_0^k\le t$, so
$2^{-k/2}=(b_0^k)^{q_0}>(b_0t)^{q_0}=t^{q_0}/\sqrt2$.
For $t\ge b_0$ take $k=1$. These choices prove the result.
\end{proof}

The two nonconstant terms of $R_m(t)$ coincide at
$t=b_0^{N-1}$. At this scale a controlled rotation can act on a
branch of normalized dimension $2^{-(N-1)}$. Both the data error
and the factor error then decrease exponentially, while their ratio
grows exponentially. This explains how a uniform H\"older bound can
coexist with a rapidly growing Lipschitz constant.

\section{A sharp inequality for symmetric compression}\label{sec:endpoint}

In this section $P_m,\Psi_m,F_m$ are as in Section~\ref{sec:six}.
Put
\[
 s=1/\beta_0,\qquad q=s/2=q_0,\qquad
 c=1+1/\sqrt2=3\cdot2^{-1/s}.
\]
In particular $1<s<4/3$ since $2^{3/4}<3/c<2$.
We use ordinary traces and unnormalized Schatten norms (quasi-norms for $0<p<1$)
$\|H\|_{S_p}=(\Tr |H|^p)^{1/p}$ unless a normalized trace is indicated.

\begin{theorem}[Sharp symmetric compression]\label{thm:sharp}
For every positive semidefinite $A$ on $m$ qubits,
\begin{equation}\label{eq:sharp}
       F_m(A)\ \ge\ \big[\tau_{2^m}(A^{q_0})\big]^{\beta_0}.
\end{equation}
For $A\ne0$ equality holds precisely for a positive multiple of a
tensor product whose factors are identities or rank-one orthogonal
projections. In particular, every projection $Q$ of rank $K$ satisfies
\[
       F_m(Q)\ge (K/2^m)^{\beta_0}.
\]
For $K>0$ the inequality is strict if the range of $Q$ cannot be obtained by
fixing pure states on a subset of the qubits and leaving all the other
qubits free.
\end{theorem}

Equivalently $\|\Psi_m(A)\|_{1/2}\ge\|A\|_{q_0}$ for the normalized
quasi-norms of Section~\ref{sec:exact}. A single rank-one qubit
projection rules out a larger input exponent. In entropy language
let $\mathcal C=(2/3)\Psi_1$ and
$H_p(\rho)=(1-p)^{-1}\log_2\Tr\rho^p$ for a state $\rho$ and $p>0$, $p\ne1$.
Then \eqref{eq:sharp} reads
\[
 H_{1/2}(\mathcal C^{\otimes m}(\rho))
 \ge m\log_2\frac{(1+\sqrt2)^2}{3}+
                  (2\beta_0-1)H_{q_0}(\rho).
\]
The first term is the minimum output entropy. The second measures
the improvement forced by a mixed input.

\paragraph{Comparison with minimum output results.}
The trace-preserving map $\mathcal C$ is the universal $1\to2$
qubit cloner \cite[Eq.~(3.3)]{werner}. Lieb and Solovej
\cite[Thms.~4.1--4.2]{lieb} optimize concave output functionals of a
single cloning channel between fully symmetric spaces. Here each pair
has its own symmetric projection. Already for two sites the output
space has dimension nine, whereas cloning one four-level system into
two gives a symmetric space of dimension ten.

For clarity, the bound at fixed trace follows from earlier work.
The Kraus operators $K_j x=\sqrt{2/3}\,P_1(x\otimes |j\rangle)$,
$j=0,1$, give the complementary channel with entries
$\Tr(K_j A K_l^*)$,
\[
 \Xi(A)=\big(\Tr(A)I+A^{\mathsf T}\big)/3
       =\tfrac13\sum_{P}\Tr(PA)\overline P ,
\]
where the sum runs over the six Pauli eigenprojections. The second
equality follows from the two-design identity. In particular $\Xi$
is entanglement breaking, as in \cite[Lem.~1]{bradler}.
By the minimum output theorem of M\"uller-Hermes, Reeb and Wolf
\cite[App.~B, Thm.~10]{mrw} at power $1/2$,
the minimum of $\Tr\sqrt{\Xi^{\otimes m}(\rho)}$ over states
is $[(1+\sqrt2)/\sqrt3]^m$. Indeed for a pure one-site input the output has
eigenvalues $2/3,1/3$ and concavity reduces the minimum to pure states.
For pure inputs the two complementary outputs have the same nonzero
spectrum. Another application of concavity and scaling gives
\begin{equation}\label{eq:priorpure}
               F_m(A)\ge b_0^m\sqrt{\Tr A}.
\end{equation}
This suffices for the linear upper estimate in Section~\ref{sec:six}.
On a rank-$K$ projection, \eqref{eq:sharp} improves the right side
by the factor $K^{\beta_0-1/2}$. The growth of this factor matters
in the uniform H\"older estimate.

\paragraph{Other forms of hypercontractivity.}
Cubitt et al.~\cite[Thm.~4]{reverse} treat product depolarizing
channels. Although $\Psi_m^*\Psi_m$ is such a channel, concavity
gives $\|\Psi_m^*\Psi_m(A)\|_{1/2}\ge\|\Psi_m(A)\|_{1/2}$ for
normalized traces. A lower bound on the left alone therefore does
not give \eqref{eq:sharp}. The erasure-channel bound of
Bao et al.~\cite[Thm.~3.2]{erasure} concerns exponents at least one.
We compare with complete reverse hypercontractivity in
Section~\ref{sec:cbgap} below.

For $M\ge0$ write
\[
       \ell_m(M)=\|(M\otimes I)P_m\|_{S_1}
                =3^m F_m(M^2).
\]
We will prove $\ell_m(M)\ge c^m(\Tr M^s)^{1/s}$.
The recursion involves the diagonal blocks of both $M$ and $M^2$.
For a projection they coincide. Keeping them separate for general
$M$ allows the induction to close.

\subsection{A determinant comparison for two blocks}

We use a spectral overlap comparison. The underlying trace-log bound
also follows by integrating the Golden--Thompson comparison used by
Audenaert \cite[proof of Thm.~4]{aud}. We give a short resolvent
proof to handle both signs with the same weights.

\begin{lemma}\label{lem:det}
Let $D,E$ be nonnegative diagonal matrices with entries $d_i,e_j$,
and let $K$ be a rectangular contraction from the space of $E$ to
that of $D$. For either sign,
\begin{equation}\label{eq:det}
 \log\det(I\pm D^{1/2}K E K^*D^{1/2})
 \ \ge\ \sum_{i,j}|K_{ij}|^2\log(1\pm d_i e_j),
\end{equation}
where the minus sign requires $\|D\|_\infty\|E\|_\infty<1$.
\end{lemma}
\begin{proof}
First let $H,L$ be Hermitian with respective eigenpairs $(h_i,u_i)$
and $(l_j,v_j)$, and suppose $h_i+l_j>0$ for every pair.
For $t\ge0$ completing the square gives
\begin{align*}
 \Tr(H+L+tI)^{-1}
 &=\max_{Z=Z^*}\{2\Re\Tr Z-\Tr Z^*(H+tI)Z-\Tr ZLZ^*\}\\
 &\le \sum_{i,j}\frac{|\langle u_i,v_j\rangle|^2}{h_i+l_j+t}.
\end{align*}
The Hermitian maximum is attained at $(H+L+tI)^{-1}$.
Dropping the Hermitian constraint permits separate maximization in
each complex entry $\langle u_i,Zv_j\rangle$, giving the second line.
Integrate using $\log x=\int_0^\infty((1+t)^{-1}-(x+t)^{-1})\,dt$.
Since the squared overlaps have row and column sums one, we obtain
\[
       \Tr\log(H+L)\ge\sum_{i,j}|\langle u_i,v_j\rangle|^2
                                  \log(h_i+l_j).
\]
For a unitary $K$ and $D>0$ take $H=D^{-1}$ and $L=\pm KEK^*$.
Subtract $\log\det D^{-1}$ to get \eqref{eq:det}. Continuity covers
zero entries of $D$. For a contraction, adjoin zero rows and columns
to $D,E$ and complete $K$ to a unitary with $K$ as its upper left
block. Such a completion follows by adjoining $(I-K^*K)^{1/2}$ below
$K$ and completing the resulting orthonormal columns. All extra terms
on the right vanish and the determinant is unchanged.
\end{proof}

We use the integral identities
\begin{align}
 x^p &=c_p\int_0^\infty \log(1+x/t)\,t^{p-1}\,dt
                &&(0<p<1),\label{eq:intlow}\\
 x^p &=c_p\int_0^\infty \big[x/t-\log(1+x/t)\big]\,t^{p-1}\,dt
                &&(1<p<2).\label{eq:inthigh}
\end{align}
In each range the integral at $x=1$ is finite and positive.
Taking $c_p$ to be its reciprocal proves the formulas by scaling.

\begin{lemma}\label{lem:align}
Suppose $Y_i\ge0$ and
$\left(\begin{smallmatrix}H_0&R\\R^*&H_1\end{smallmatrix}\right)\ge0$.
For $B=\left(\begin{smallmatrix}Y_0+H_0&R\\R^*&Y_1+H_1\end{smallmatrix}\right)$,
\begin{equation}\label{eq:phaseblock}
 \Tr\sqrt B\ \ge\ \tfrac12\sum_{i=0}^1
                \big(\Tr\sqrt{Y_i}+\Tr\sqrt{Y_i+2H_i}\big).
\end{equation}
\end{lemma}
\begin{proof}
This is the trace submodularity inequality of Sagnol
\cite[Prop.~2.3]{sagnol} applied to the square root.
Indeed put $Y=\diag(Y_0,Y_1)$, $H=B-Y$ and $Z=\diag(I,-I)$.
For any $Y,H,L\ge0$ one has
\[
 \Tr\sqrt{Y+H+L}+\Tr\sqrt Y
       \le \Tr\sqrt{Y+H}+\Tr\sqrt{Y+L}.
\]
To check the complex Hermitian case directly, first take $Y>0$.
The derivative of $\Tr\sqrt{Y+tH}$ is
$\tfrac12\Tr H(Y+tH)^{-1/2}$, which can only decrease when $Y$
is replaced by $Y+L$, by operator antitonicity of the inverse
square root. Integrate for $0\le t\le1$ and pass to the limit for
singular $Y$. Now take $L=ZHZ$. The two traces on the right coincide
and $Y+H+L$ is block diagonal, giving \eqref{eq:phaseblock}.
\end{proof}

\subsection{An inequality for the two diagonal compressions}

For a two-block decomposition let $\mathcal E$ delete the off-diagonal
blocks. The next lemma relates two quantities which move in opposite
directions under this operation.

\begin{lemma}\label{lem:pinch}
Let $1<s<2$, $q=s/2$ and
$\kappa=(2^{1-q}-1)/(1-2^{1-s})$. For every $M\ge0$,
\begin{equation}\label{eq:trade}
  \Tr\big(\mathcal E(M^2)\big)^q+\kappa\Tr(\mathcal E M)^s
         \ \ge\ (1+\kappa)\Tr M^s .
\end{equation}
The coefficient $\kappa$ is the largest possible. Equality holds
precisely when separate unitary changes of coordinates within the
two blocks give an orthogonal sum of nonnegative one-dimensional
terms on either side and matrices
$a\left(\begin{smallmatrix}1&1\\1&1\end{smallmatrix}\right)$,
$a>0$, each joining one coordinate from each side.
\end{lemma}
\begin{proof}
Write
\[
 M=\begin{pmatrix}A&B\\ B^*&C\end{pmatrix},\qquad
 B=A^{1/2}KC^{1/2},\qquad \|K\|_\infty\le1.
\]
Indeed positivity gives $|x^*By|^2\le(x^*Ax)(y^*Cy)$ by restriction
to two vectors. Thus $B$ vanishes on $\ker C$ and $B^*$ on $\ker A$.
Taking $K=A^{-1/2}BC^{-1/2}$ with inverses on the supports and zero
elsewhere gives the asserted contraction.
Take eigenbases of $A,C$ with eigenvalues $a_i,b_j$, respectively,
and set $w_{ij}=|K_{ij}|^2$ in these bases. Write $a=a_i,b=b_j$
inside sums. We first show
\begin{equation}\label{eq:loss}
 \Tr M^s-\Tr A^s-\Tr C^s
   \le\sum_{ij}w_{ij}\big[(a+b)^s-a^s-b^s\big].
\end{equation}
For $t>0$ use $D=A(tI+A)^{-1}$ and $E=C(tI+C)^{-1}$ in
Lemma~\ref{lem:det}. The Schur complement of $tI+M$ gives
\begin{align*}
 &\log\det(tI+A)+\log\det(tI+C)-\log\det(tI+M)\\
 &\qquad=-\log\det(I-\sqrt D K E K^*\sqrt D)
   \le\sum_{ij}w_{ij}\log\frac{(t+a)(t+b)}{t(t+a+b)} .
\end{align*}
In \eqref{eq:inthigh} the terms linear in the eigenvalues cancel
on each side of \eqref{eq:loss}. Integration therefore proves that bound.

The second comparison uses the same $w_{ij}$ and gives
\begin{equation}\label{eq:gain}
 \begin{aligned}
 &\Tr(A^2+BB^*)^q+\Tr(C^2+B^*B)^q-\Tr A^s-\Tr C^s\\
 &\qquad\ge\sum_{ij}w_{ij}\big[(a+b)^q(a^q+b^q)-a^s-b^s\big].
 \end{aligned}
\end{equation}
Indeed, with $D=A(tI+A^2)^{-1}$ and $E=C$, the plus sign of
\eqref{eq:det} gives
\[
 \log\det(tI+A^2+BB^*)-\log\det(tI+A^2)
 \ge\sum_{ij}w_{ij}\log\frac{t+a^2+ab}{t+a^2}.
\]
Integrate by \eqref{eq:intlow} with $p=q$ and add the corresponding
estimate with the two blocks exchanged. This proves \eqref{eq:gain},
including singular $A$ and $C$.

It remains to verify the scalar inequality
\begin{equation}\label{eq:scalar}
 f(x):=x^q+(1-x)^q+\kappa\big[x^s+(1-x)^s\big]\ge1+\kappa,
       \qquad 0\le x\le1 .
\end{equation}
Put $z=|1-2x|$. For $r=q$ or $s$ define
\[
 h_r(x)=\frac{x^r+(1-x)^r-1}{2^{1-r}-1}
    =1-\sum_{k\ge1}d_k(r)z^{2k},\qquad
 d_k(r)=\frac{\binom{r}{2k}}{2^{r-1}-1}.
\]
The identity follows by the binomial series on $0\le z<1$.
For both exponents all the coefficients $d_k(r)$ are positive,
and taking $z\uparrow1$ shows that their sum is one.
The ratios $d_k(q)/d_k(s)$ strictly increase with $k$. Indeed the
quotient of successive ratios is
\[
      \frac{(2k-q)(2k+1-q)}{(2k-s)(2k+1-s)}>1 .
\]
Since the two sequences have equal sum, $d_k(q)-d_k(s)$ changes
sign once, from negative to positive, allowing a zero at the crossing.
Multiplication by the decreasing weights $z^{2k}$ and summation give
$h_q(x)\ge h_s(x)$, strictly when $0<z<1$. This is \eqref{eq:scalar},
with equality exactly at $0,1/2,1$.

For $a+b>0$ use $x=a/(a+b)$ in \eqref{eq:scalar} and multiply by
$(a+b)^s$. This shows that the right side of \eqref{eq:gain} is
at least $1+\kappa$ times that of \eqref{eq:loss}. The zero pair
contributes nothing. Rearrangement gives \eqref{eq:trade}.

For equality, take $K$ to be zero off the supports of $C$ and $A$
on its input and output, respectively. The strict scalar comparison
forces $K_{ij}=0$ whenever $a_i\ne b_j$. Within each common positive
eigenspace pair, singular value decomposition of $K$ splits $M$ into
one-dimensional terms and matrices
$a\left(\begin{smallmatrix}1&v\\v&1\end{smallmatrix}\right)$
with $a>0$ and $0\le v\le1$. In such a block \eqref{eq:loss} is
strict if $0<v<1$, since
\[
  \log(1-v^2 y)>v^2\log(1-y),\qquad y=a^2/(t+a)^2,\quad t>0.
\]
Thus only $v=0,1$ remain. Direct substitution verifies equality
on every listed summand. The single $v=1$ block has
$\Tr(\mathcal E M)^s<\Tr M^s$, so increasing $\kappa$ fails.
\end{proof}

\subsection{Balancing two traces and closing the induction}

\begin{proof}[Proof of the inequality in Theorem~\ref{thm:sharp}]
Return to $s=1/\beta_0$ and $q=q_0$.
Induct on $m$, starting at $\ell_0(x)=x$ for $x\ge0$.
For $m\ge1$ let $M_i$ be the two block columns of $M$ in some
basis of the first qubit, $M_{ii}$ its diagonal blocks, and put
\[
       A_i=(M_i\otimes I)P_{m-1},\qquad i=0,1.
\]
In the symmetric basis $|00\rangle,(|01\rangle+|10\rangle)/\sqrt2,
|11\rangle$ on the first pair, and after rearranging output legs,
the trace norm defining $\ell_m(M)$ is that of
\[
 G=\begin{pmatrix}A_0&A_1/\sqrt2&0\\0&A_0/\sqrt2&A_1\end{pmatrix}.
\]
The zero singular values from the antisymmetric space do not affect
the norm. Apply Lemma~\ref{lem:align} to
\[
 2GG^*=\diag(2A_0A_0^*,2A_1A_1^*)+
        \begin{pmatrix}A_1\\A_0\end{pmatrix}
        \begin{pmatrix}A_1^*&A_0^*\end{pmatrix}.
\]
After dividing by $\sqrt2$ this yields
\begin{equation}\label{eq:twoterms}
 \ell_m(M)\ge\|[A_0\ A_1]\|_{S_1}
                     +\tfrac12\sum_i\|A_i\|_{S_1}.
\end{equation}
For the row $[A_0\ A_1]$, delete the off-diagonal blocks relative
to its input labels and the first output qubit of $M$.
This operation averages the row with its left and right multiplication
by the corresponding block sign matrices, so it contracts trace norm.
The two remaining blocks are $(M_{ii}\otimes I)P_{m-1}$.
Also $M_i^*M_i=(M^2)_{ii}$, whence comparison of Gram matrices gives
\[
 \ell_m(M)\ge \sum_{i=0}^1
   \left[\ell_{m-1}(M_{ii})+
         \tfrac12\ell_{m-1}\!\left(\sqrt{(M^2)_{ii}}\right)\right].
\]
Both kinds of smaller inputs are positive semidefinite, with unrestricted
rank. Set
\[
       u_i=\Tr M_{ii}^s,\qquad v_i=\Tr\big((M^2)_{ii}\big)^q .
\]
The induction hypothesis now gives
\begin{equation}\label{eq:unbalanced}
        \ell_m(M)\ge c^{m-1}\sum_{i=0}^1
                  \left(u_i^{1/s}+\tfrac12 v_i^{1/s}\right).
\end{equation}

Choose the first basis so that $u_0=u_1$ and $v_0=v_1$ simultaneously.
Indeed the two rank-one basis projections are
$(I\pm n\cdot(X,Y,Z))/2$ with $n\in S^2$. The pair of differences
$(u_0-u_1,v_0-v_1)$ is continuous in $n$, independent of phases,
and odd. It vanishes somewhere by the Borsuk--Ulam theorem.
For this case, a nowhere vanishing pair could be normalized to an
odd map $S^2\to S^1$. Its restriction to the equator would have odd
winding number, since a continuous argument changes by a fixed odd
multiple of $\pi$ over each half turn. Extension over the hemisphere
forces winding number zero. Finally, local conjugation of $M$ leaves
$\ell_m(M)$ unchanged, since simultaneous equal rotations of the two
copies commute with $P_m$.

Normalize $\Tr M^s=1$, omitting the trivial zero case, and write
$u=u_0+u_1$, $v=v_0+v_1$. Lemma~\ref{lem:pinch} gives
$v\ge1+\kappa-\kappa u$. Moreover
\[
               2^{1-s}\le u\le1 .
\]
Indeed, for the block sign $Z$ let $N=ZMZ$ and
$\mathcal E M=(M+N)/2$. Convexity gives the upper bound.
For the lower one, $M\le 2\mathcal E M$ and operator monotonicity of
$x^{s-1}$ imply
\[
 1\le2^{s-1}\Tr M(\mathcal E M)^{s-1}
       =2^{s-1}\Tr(\mathcal E M)^s.
\]
Consequently \eqref{eq:unbalanced} yields
\[
 \frac{\ell_m(M)}{c^{m-1}}
 \ge 2^{1-1/s}\big(u^{1/s}+\tfrac12 v^{1/s}\big)
 \ge 2^{1-1/s}\big(u^{1/s}+\tfrac12(1+\kappa-\kappa u)^{1/s}\big).
\]
The last function is strictly concave in $u$. At $u=2^{1-s}$
the quantity $1+\kappa-\kappa u$ is $2^{1-q}$ and the value is $1+1/\sqrt2$.
At $u=1$ the value is $3\cdot 2^{-1/s}$. Both equal $c$.
This completes the induction. Taking $M=\sqrt A$ and using
$(c/3)^m=2^{-m/s}$ proves \eqref{eq:sharp}.
\end{proof}

\subsection{All equality cases}

\begin{proof}[Proof of the equality assertion in Theorem~\ref{thm:sharp}]
Let $M\ne0$ attain equality. Use the balanced basis and normalization
from the proof. Equality holds throughout the lower-bound chain, and
strict concavity forces $u=1$ or $u=2^{1-s}$. We use strict convexity
of $\Tr H^s$ and strict concavity of $\Tr\sqrt H$ for $H\ge0$.
Both follow by diagonalizing a midpoint and applying scalar Jensen
in each diagonal entry and then to the two entries being averaged.
Equality requires each basis vector to be a common eigenvector with
the same eigenvalue for both matrices.

\emph{Upper endpoint.}
Equality in the convexity bound for the pinching gives
$M=N=\diag(A,C)$. In this case $A_0^*A_1=0$, so $G^*G$ is block
diagonal and
\[
 \ell_m(M)=\sum_i\|A_i\|_{S_1}+
       \Tr\sqrt{(A_0^*A_0+A_1^*A_1)/2}.
\]
The row in \eqref{eq:twoterms} has norm $\sum_i\|A_i\|_{S_1}$.
Thus equality requires $A_0^*A_0=A_1^*A_1$ by strict concavity.
Equivalently $\Psi_{m-1}(A^2)=\Psi_{m-1}(C^2)$. The map is injective
by \eqref{eq:depol}, hence $A=C$ and $M=I_2\otimes A$.

\emph{Lower endpoint.}
Equality in the operator monotonicity step gives
$\Tr M[(M+N)^r-M^r]=0$ with $r=s-1\in(0,1)$.
To cover singular matrices as well, use
$x^r=d_r\int_0^\infty x(x+t)^{-1}t^{r-1}\,dt$, with $d_r>0$
given by scaling. Inversion reverses order, so the continuous function
\[
 t\longmapsto\Tr M[(M+tI)^{-1}-(M+N+tI)^{-1}]
\]
is nonnegative and the integral with positive weight $t^r$ vanishes.
The displayed expression is therefore zero for every $t>0$.
Multiplying by $t^2$ and letting $t\to\infty$ gives $\Tr MN=0$.
Thus $MN=0$ by positivity.

Write $M=VTV^*$ with $V$ an isometry onto the support and $T>0$.
Orthogonality of the ranges of $V$ and $ZV$ gives $V^*ZV=0$.
In block form this means
\[
 V=2^{-1/2}\begin{pmatrix}V_0\\V_1\end{pmatrix},
      \qquad V_i^*V_i=I .
\]
Since $M_i=VTV_i^*/\sqrt2$ and $M_{ii}=V_iTV_i^*/2$, the norm of
the $i$th diagonal block retained in the row pinching is
$\|A_i\|_{S_1}/\sqrt2$. Equality in that pinching implies
\[
   \Tr\sqrt{(A_0A_0^*+A_1A_1^*)/2}
      =\tfrac12\sum_i\|A_i\|_{S_1}.
\]
Strict concavity now gives $A_0A_0^*=A_1A_1^*$. Cancel $VT\otimes I$
and its adjoint on the support to obtain
\[
 (V_0^*\otimes I)P_{m-1}(V_0\otimes I)
        =(V_1^*\otimes I)P_{m-1}(V_1\otimes I).
\]
The first-leg coefficients of $P_{m-1}$ span the full matrix algebra,
since $4P_1=3I\otimes I+X\otimes X+Y\otimes Y+Z\otimes Z$.
It follows that $V_0^*DV_0=V_1^*DV_1$ for every $D$. By trace duality,
$V_0HV_0^*=V_1HV_1^*$ for every matrix $H$ on the support coordinates.
Taking $H=|j\rangle\langle j|$ shows that corresponding columns
agree up to phases. Taking $H=|j\rangle\langle k|$ makes all those
phases identical. Thus $V_1=e^{i\phi}V_0$ and $M$ factors as a
rank-one projection on the first qubit times $V_0TV_0^*$.

Both $\ell_m$ and the unnormalized Schatten $s$-norm multiply on
tensor products. On one qubit the identity and any rank-one projection
attain equality, so the remaining factor must itself attain equality.
Induction gives the claimed list for $M$ and hence for $A=M^2$.
Multiplicativity also proves the converse.
\end{proof}

\subsection{Consequences for other input exponents and for a reference}

The same theorem determines the sharp unnormalized bound at every
input exponent $p>0$,
\[
 \inf_{0\ne A\ge0}
 \frac{\|\Psi_m(A)\|_{S_{1/2}}}{\|A\|_{S_p}}
    =\min\left\{\frac{9}{2^{1/p}},\,
                      (1+1/\sqrt2)^2\right\}^{m}.
\]
For $p\le q_0$ use $\|A\|_p\le\|A\|_{q_0}$ in normalized norms
and test the identity. For $p\ge q_0$ use
$\|A\|_{S_p}\le\|A\|_{S_{q_0}}$ in unnormalized norms and
test a rank-one product projection. At $p=q_0$ the two constants
agree. For $p\ge1$ the value also follows from \eqref{eq:priorpure}
and $\|A\|_{S_p}\le\Tr A$.

For a projection $Q$ of rank $K\ge1$, let $\xi$ be any unit vector
purifying $Q/K$. Apply a Stinespring isometry for $\mathcal C$ to
each physical qubit of $\xi$. The two complementary marginals
have the same nonzero spectrum. Thus
\begin{align}
 \Tr\sqrt{(\Xi^{\otimes m}\otimes\id)(\xi\xi^*)}
 &=\frac{(2/3)^{m/2}3^m}{\sqrt K}\,F_m(Q)\notag\\
 &\ge\left(\frac{1+\sqrt2}{\sqrt3}\right)^m K^{\beta_0-1/2}.
 \label{eq:reference}
\end{align}
The rank factor is necessary for the sharp estimate. Equality holds
for every choice of the fixed pure qubits and free qubits in
Theorem~\ref{thm:sharp}, and only for those subspaces.

\subsection{The effect of an auxiliary system}\label{sec:cbgap}

The reference in \eqref{eq:reference} comes from purifying the input.
Allowing an arbitrary untouched auxiliary in \eqref{eq:sharp} would
change the problem. For example, let $B$ be the projection onto
$(|00\rangle+|11\rangle)/\sqrt2$. Then $(\id_2\otimes\Psi_1)(B)$
has two nonzero eigenvalues, both $3/4$. Indeed, the two vectors
obtained by inserting $|j\rangle$ into the extra leg and projecting
onto the symmetric space are orthogonal with squared norms $3/4$.
The normalized square-root trace is $1/(2\sqrt3)<4^{-\beta_0}$.

A separate comparison is needed for the completely bounded
co-quasi-norms in \cite[Defs.~1 and 4, Thm.~1.6]{cb}
and \cite[Thm.~3.4]{cbmulti}. The former proves supermultiplicativity and the latter
multiplicativity for a quantity defined using two indices. We give an explicit bound showing the
size of the difference. For $1/2\le p<1$ let $r_p=p/(1-p)$ and set
\[
 N_p(X)=\sup_{\|a\|_{S_{2r_p}},\,\|b\|_{S_{2r_p}}\le1}
            \|(a\otimes I)X(b\otimes I)\|_{S_p}.
\]
Here $E$ runs over finite-dimensional auxiliary spaces and $a,b$
act on $E$. By polar decomposition the supremum is unchanged if
both are positive, since the outer unitaries preserve singular values. This is the mixed quasi-norm
with auxiliary index one and system index $p$, using unnormalized
traces. The positive completely bounded co-quasi-norm in question is
\[
 \gamma_m=\inf_{E,\,0\ne X\ge0}
         \frac{N_{1/2}((\id_E\otimes\Psi_m)(X))}{N_{q_0}(X)} .
\]

\begin{proposition}\label{prop:gap}
For every $m\ge1$,
\[
 \gamma_m\le\left(\tfrac34\,2^{1/q_0}\right)^m
    < c^{2m}
    =\inf_{0\ne A\ge0}\frac{\|\Psi_m(A)\|_{S_{1/2}}}{\|A\|_{S_{q_0}}}.
\]
\end{proposition}
\begin{proof}
Take $d=2^m$, $E=\C^d$ and $X=B^{\otimes m}$, with auxiliary legs
grouped together. Choosing $a=b=d^{-1/(2r_{q_0})}I$ gives
$N_{q_0}(X)\ge d^{1-1/q_0}$. Put $Y=(\id_E\otimes\Psi_m)(X)$.
By the one-pair computation, $\rank Y=d$. The ordinary partial
trace of $Y$ over the output is $(3/4)^m I_E$, since $\Psi_1$
scales the ordinary trace by $3/2$. For $a,b$ of unnormalized Hilbert--Schmidt
norm at most one, Cauchy--Schwarz on the singular values and then
on the two factors of $Y=\sqrt Y\sqrt Y$ gives
\begin{align*}
 \|(a\otimes I)Y(b\otimes I)\|_{S_{1/2}}
 &\le d\,\|(a\otimes I)Y(b\otimes I)\|_{S_1}\\
 &\le d\,\|(a\otimes I)\sqrt Y\|_{S_2}
                 \|\sqrt Y(b\otimes I)\|_{S_2}
 \le d(3/4)^m .
\end{align*}
Both Bell-test norms attain the displayed bounds. For the input,
the filtered rank-one matrix has Schatten $q_0$ quasi-norm
$\|a\|_{S_2}\|b\|_{S_2}/d\le d^{-1/r_{q_0}}$ by comparison of
Schatten norms. For the output use $a=b=I/\sqrt d$, since the $d$
nonzero eigenvalues of $Y$ are all $(3/4)^m$.
Dividing gives the claimed upper bound.
Since $2^{1/q_0}=9/c^2$ and $4c^4>27$, the comparison is strict.
The ordinary infimum follows from Theorem~\ref{thm:sharp}.
\end{proof}

In particular, substituting the completely bounded constant in a
tensor product estimate would lose an exponential factor. The
calculation gives an upper bound on $\gamma_m$ and does not require
a formula for its exact value.

\subsection{A binary comparison with quantum side information}\label{sec:binary}

Consider a binary classical variable $X$ and a quantum system $B$
in the state $\rho_{XB}=\sum_{i=0}^1|i\rangle\langle i|\otimes R_i$,
where $R_i\ge0$ and $\Tr(R_0+R_1)=1$. For $r>0$, $r\ne1$, put
\[
 J_r=\Tr(R_0^r+R_1^r)^{1/r},\qquad
 H_r^\uparrow(X|B)=\frac{r}{1-r}\log_2 J_r .
\]
This is the optimized Petz conditional R\'enyi entropy
\cite[Lem.~1, Eq.~(27)]{tbh}. When the two matrices commute it is
Arimoto's classical conditional entropy. In that case the following
line segment is the binary specialization of the upper entropy bound
of Sakai and Iwata \cite[Def.~2, Thm.~8, Eq.~(368)]{sakai},
at the orders $1/s$ and $2/s$. The negative logarithmic prefactor
at $2/s>1$ turns their upper entropy bound into a lower bound on $J_{2/s}$.

\begin{corollary}\label{cor:binary}
For every $1<s<2$, with $q=s/2$ and $\kappa$ as in
Lemma~\ref{lem:pinch},
\begin{equation}\label{eq:binary}
      2^{1-q} J_{2/s}+\kappa\,2^{1-s}J_{1/s}\ge 1+\kappa .
\end{equation}
Equality holds precisely when $R_0,R_1$ commute and in a common
eigenbasis each eigenvalue pair is equal or contains a zero.
For $\dim B\ge2$ the entire segment joining $(J_{1/s},J_{2/s})=(1,1)$ and
$(2^{s-1},2^{q-1})$ is attained.
\end{corollary}
\begin{proof}
Put $D_i=R_i^{1/s}$ and conjugate $\diag(D_0,D_1)$ by the two-block
Hadamard unitary. The resulting $M$ has both diagonal blocks
$A=(D_0+D_1)/2$ and off-diagonal block $B_0=(D_0-D_1)/2$.
Both diagonal blocks of $M^2$ are $(D_0^2+D_1^2)/2$.
Since $\Tr M^s=1$, Lemma~\ref{lem:pinch} gives \eqref{eq:binary}.

At equality Lemma~\ref{lem:pinch} pairs only equal eigenvalues of the two diagonal blocks. Hence
$AB_0=B_0 A$, so $D_0,D_1$ commute. In their common eigenbasis
the allowed singular values of $A^{-1/2}B_0 A^{-1/2}$ on the
support of $A$ are zero and one. Thus each pair of eigenvalues
of $D_0,D_1$ coincides or contains a zero. The criterion is unchanged
on taking $s$th powers. Conversely, substitution on each joint
eigenvector gives equality for those pairs. The endpoints
are realized by $(R_0,R_1)=(1,0)$ and $(1/2,1/2)$ on a
one-dimensional space. Taking their direct sum with weights
$\lambda,1-\lambda$ gives the segment by homogeneity and additivity
on direct sums. Finally $1\le J_{1/s}\le2^{s-1}$ by trace
superadditivity of the $s$th power and convexity, respectively.
For the former bound use $(D_0+D_1)^{s-1}\ge D_i^{s-1}$ against
$D_i$ and sum.
\end{proof}

\section{Discussion}\label{sec:discussion}

\paragraph{Identifiability and conditioning.}
Even when every local moment map has full range, several groupings of
the finest factors can fit the same data. Theorem~\ref{thm:exact}
describes all such groupings under irreducibility. There is a separate
obstruction to stability. A subspace of large normalized dimension
can carry very little probability under a biased source, as in
Proposition~\ref{prop:bias}. Balance and relative error control give
two ways to address this obstruction. It remains to express the
constants in Theorem~\ref{thm:balanced} in terms of measurable local
parameters. The compactness argument gives no practical bound on the
number of sites used in the localization step.

\paragraph{Near equality in symmetric compression.}
Let $\mathcal P_m$ denote the nonzero projections attaining equality
in Theorem~\ref{thm:sharp} and put
\[
 \Delta_m(Q)=\frac{F_m(Q)}{\tau_{2^m}(Q)^{\beta_0}}-1
 \qquad (Q=Q^*=Q^2\ne0).
\]
For fixed $m$, compactness and the equality classification imply
that $\Delta_m(Q)\to0$ forces the operator norm distance to
$\mathcal P_m$ to tend to zero. This implication has no modulus
uniform in $m$, even if $\mathcal P_m$ contains projections of the
same rank as $Q$.

First let $m\ge3$, $P=|0\rangle\langle0|\otimes I_{2^{m-1}}$
and $K=2^{m-1}$. Delete any unit vector $\psi\in\ran P$ by taking
$Q_-=P-|\psi\rangle\langle\psi|$. Positivity of $\Psi_m$ and
operator monotonicity of the square root give $F_m(Q_-)\le F_m(P)$.
Consequently
\[
 0\le\Delta_m(Q_-)\le\left(\frac{K}{K-1}\right)^{\beta_0}-1
     \longrightarrow 0.
\]
Every member of $\mathcal P_m$ has rank a power of two, whereas
$K-1$ is not a power of two. Projections of different ranks have
operator norm distance one, since the larger range meets the
orthogonal complement of the smaller one nontrivially.

The obstruction persists if we restore the rank. Choose orthogonal
unit vectors $u,v$ on the last $m-1$ qubits. With
$|0u\rangle=|0\rangle\otimes u$ and similarly for $|1v\rangle$, set
\[
 Q=P-|0u\rangle\langle0u|+|1v\rangle\langle1v|.
\]
Then $\rank Q=K$ and $F_m(P)=b_0$. Trace subadditivity of the
square root (take $Y=0$ in the proof of Lemma~\ref{lem:align}),
monotonicity and scalar Jensen give
\[
 F_m(Q)\le b_0+F_m(|1v\rangle\langle1v|)\le b_0+2^{-m/2}.
\]
Thus $0\le\Delta_m(Q)\le 2^{-m/2}/b_0$, yet
\[
        \inf_{R\in\mathcal P_m}\|Q-R\|_\infty=1 .
\]
Indeed, a rank-$K$ extremizer fixes exactly one qubit to a pure
state. If it fixes the first qubit, $\ran Q$ contains
$\C^2\otimes\lin\{v\}$, hence a unit vector orthogonal to $\ran R$.
If it fixes qubit $j>1$, the tail subspace with the orthogonal
state at $j$ has dimension $2^{m-2}$. It contains a unit vector
$w\perp u$. Then $|0w\rangle\in\ran Q$ is orthogonal to $\ran R$.

One can take $u=|0^{m-1}\rangle$ and
$v=(|01\rangle+|10\rangle)\otimes|0^{m-3}\rangle/\sqrt2$.
The state $Q/K$ is then entangled, since conditioning on outcome
$1$ at the first site leaves a Bell pair on sites two and three.
For this construction, $\|Q-P\|_2=\sqrt{2/2^m}$ in normalized
Hilbert--Schmidt norm. Whether a small relative deficit controls
distance in that norm uniformly in $m$ remains open here.

\appendix
\section{Removing diagonal phases from a Hadamard basis}\label{app:stab}

Theorem~\ref{thm:sharp} compares a compression with a function of
the input eigenvalues. The following additional comparison orders
two compressions with the same input spectrum. Write $H_2$ for the
normalized Hadamard matrix. Here a stabilizer basis means the
joint eigenbasis of one fixed family of $m$ commuting Pauli strings
with linearly independent binary labels.

\begin{proposition}\label{prop:stab}
Put $A_0=H_2^{\otimes m}\operatorname{diag}(a_u)H_2^{\otimes m}$
with $a_u\geq0$. For every diagonal unitary $D$,
\[
                     F_m(DA_0D^*)\geq F_m(A_0).
\]
Up to local unitaries, individual phases and reordering, every
stabilizer basis is of the form $D H_2^{\otimes m}|u\rangle$.
\end{proposition}
\begin{proof}
\emph{Removing phases from a sum of positive matrices.}
Write $Q_0=|-\rangle\langle-|$, where
$|-\rangle=(|0\rangle-|1\rangle)/\sqrt2$, and $Q_1=\I_2$.
For $x\in\mathbb F_2^m$ set $Q_x^{[m]}=\bigotimes_i Q_{x_i}$.
Consider any finite sum
\[
       M=\sum_j D_j Q_{x(j)}^{[m]}D_j^*\otimes W_j
\]
with $D_j$ diagonal unitaries and $W_j$ positive semidefinite
matrices on a common auxiliary space. We claim that replacing all
$D_j$ by the identity cannot increase $\Tr\sqrt M$.

Use induction from $m=0$. Split the first bit. Terms with
$x(j)_1=1$ give a block diagonal matrix with blocks $Y_0,Y_1$.
The remaining terms form a positive matrix with diagonal blocks
$A_0',A_1'$. By Lemma~\ref{lem:align}, it suffices to consider
$Y_b$ and $Y_b+2A_b'$ for $b=0,1$. Each is a sum of the same
form on $m-1$ bits, since each diagonal entry of $Q_0$ is $1/2$.
The induction hypothesis removes the restricted phases separately
in each sum. When all phases are absent, $Y_0=Y_1=Y$ and
$A_0'=A_1'=A'$ with off-diagonal block $-A'$. The Hadamard
transform on the first bit then gives the two blocks $Y$ and
$Y+2A'$, attaining the lower bound in \eqref{eq:phaseblock}.
This proves the claim.

\emph{The complementary channel.}
Write $D|s\rangle=d_s|s\rangle$, $w=\sum_u\sqrt{a_u}|u\rangle$
and $Z^s=\bigotimes_i Z^{s_i}$. A purification of $DA_0D^*$,
with squared norm $\sum_u a_u$, is
\[
          \xi=2^{-m/2}\sum_s d_s|s\rangle\otimes Z^s w .
\]
The two marginals obtained by applying a Stinespring isometry for
$\mathcal C^{\otimes m}$ to the first register of $\xi$ have the
same nonzero spectrum. They are $(2/3)^m\Psi_m(DA_0D^*)$ and
$(\Xi^{\otimes m}\otimes\id)(\xi\xi^*)$. Conjugating the output of
$\Xi$ by the Pauli $Y$ gives
\[
 B\longmapsto \frac{2\Tr(B)\I-B}{3}
              =\frac{XBX+YBY+ZBZ}{3}.
\]
The second marginal is therefore unitarily equivalent to the
uniform mixture of the translates of $\xi$ by $Z^zX^x$ on the
first register, where $(x_i,z_i)\ne(0,0)$ at every site.

After the translation apply the same controlled unitary
$\sum_s |s\rangle\langle s|\otimes Z^s$ to both registers. The
resulting vector is
\[
 \left(2^{-m/2}\sum_s(-1)^{s\cdot z}d_{s+x}|s\rangle\right)
              \otimes Z^x w .
\]
At fixed $x$, summing the outer products over the allowed $z$
selects $|-\rangle$ wherever $x_i=0$ and sums over both Hadamard
vectors wherever $x_i=1$. Thus the transformed marginal is
$3^{-m}M$ with
\[
 M=\sum_x D_x Q_x^{[m]}D_x^*\otimes Z^xww^* Z^x,
 \qquad D_x|s\rangle=d_{s+x}|s\rangle .
\]
Comparing the two spectra gives
$F_m(DA_0D^*)=3^{-m}2^{-m/2}\Tr\sqrt M$.
The claim removes all $D_x$, giving $F_m(A_0)$ as a lower bound.

\emph{Reduction of a stabilizer basis.}
We apply the generator reduction for a single stabilizer state
\cite[Thm.~1]{vddm} simultaneously to the full joint eigenbasis
of $m$ independent commuting Pauli strings. Local unitaries preserve
$F_m$ since their action on both copies commutes with $P_m$.
Record the labels $(x,z)$ of the generators $X^x Z^z$, up to
phase, as the rows of a binary matrix $[B\ C]$. Use local
Hadamards to maximize the rank $r$ of $B$. By changing generators
and ordering sites, arrange that the first $r$ columns of $B$
are the first $r$ coordinate vectors and its bottom $m-r$ rows
are zero. For $j>r$, column $j$ of $C$ must vanish on the bottom
rows, since otherwise interchanging the two columns at $j$ raises
the rank. Commuting with the first $r$ generators then forces the
bottom rows of $C$ to vanish also in their first $r$ entries.
Independence gives $r=m$.

Row reduction gives $[I_m\ L]$ with $L=L^{\mathsf T}$ by
commutation. Local phase gates remove the diagonal of $L$.
The diagonal unitary with entries
$d_s=(-1)^{\sum_{i<j}L_{ij}s_i s_j}$ conjugates $X_i$ to
$X_i\prod_j Z_j^{L_{ij}}$. Hence the whole joint eigenbasis has
the asserted form, up to phases and ordering. Finally the
isotropic binary span of any commuting Pauli family extends to a
maximal isotropic subspace. Indeed, for an isotropic span $S$
of dimension less than $m$, its binary symplectic orthogonal
complement has dimension $2m-\dim S>\dim S$, so a vector in
$S^\perp\setminus S$ may be adjoined. The associated stabilizer code
projection is diagonal in the resulting basis.
\end{proof}

\paragraph{Data, code and reproducibility.}
No experimental data are used. The accompanying script
\texttt{RD01\_Checks\_v4.py} uses Python~3 and NumPy to check
finite-dimensional examples, equality cases and counterexamples.
The supplement includes the output of a reference run. These
numerical checks illustrate the analytic proofs.

\paragraph{Author contributions and use of AI.}
Yangcheng Li formulated the research question within the
\emph{Relational Dynamics} project and directed the investigation.
OpenAI ChatGPT assisted with literature searches and comparisons,
the development and checking of proofs and examples, the writing
and execution of verification code, and the drafting and revision
of the manuscript.


\begingroup
\small
\begin{thebibliography}{99}
\rightskip=0pt plus 1.5em
\item[]\hspace*{-\leftmargin}\emph{Theorem and equation numbers in citations follow the linked preprints where available.}

\bibitem{RD} Y.~Li, \emph{Relational Dynamics and the Emergence of Physical Structure},
\href{https://liyc-math.github.io/unification.html}{edition w001}, 23 December 2026.
\href{https://github.com/liyc-math/liyc-math.github.io/releases/download/rd-r000001-5cfaabd247b1/monograph.pdf}{Complete monograph}.

\bibitem{Stationary} Y.~Li, \emph{Optimal Marginal Order for Learning Two-Body Hamiltonians from Stationary States}, companion manuscript (2026).

\bibitem{Prediction} Y.~Li, \emph{Predicting Quantum Dynamics from Static Data with Hidden Subsystems}, companion manuscript (2026).

\bibitem{Distance} Y.~Li, \emph{Distance Laws for Predicting Quantum Dynamics from Stationary States}, companion manuscript (2026).

\bibitem{werner} R.~F.~Werner,
\href{https://doi.org/10.1103/PhysRevA.58.1827}{Optimal cloning of pure states},
\emph{Phys. Rev. A} \textbf{58}, 1827--1832 (1998). \arx{quant-ph/9804001}.

\bibitem{zll} P.~Zanardi, D.~A.~Lidar and S.~Lloyd,
\href{https://doi.org/10.1103/PhysRevLett.92.060402}{Quantum tensor product structures are observable induced},
\emph{Phys. Rev. Lett.} \textbf{92}, 060402 (2004). \arx{quant-ph/0308043}.

\bibitem{sorkin} R.~D.~Sorkin,
\href{https://doi.org/10.1142/9789811270437_0022}{An inside view of the tensor product},
in \emph{Particles, Fields and Topology: Celebrating A.~P.~Balachandran}, Chap.~22 (World Scientific, 2023). \arx{2303.14596}.

\bibitem{flps} S.~Friedland, C.-K.~Li, Y.-T.~Poon and N.-S.~Sze,
\href{https://doi.org/10.1063/1.3578015}{The automorphism group of separable states in quantum information theory},
\emph{J. Math. Phys.} \textbf{52}, 042203 (2011). \arx{1012.4221}.

\bibitem{CPR} J.~S.~Cotler, G.~R.~Penington and D.~H.~Ranard,
\href{https://doi.org/10.1007/s00220-019-03376-w}{Locality from the spectrum},
\emph{Commun. Math. Phys.} \textbf{368}, 1267--1296 (2019). \arx{1702.06142}.

\bibitem{deville} Y.~Deville and A.~Deville,
\href{https://doi.org/10.1103/PhysRevA.101.042332}{Quantum process tomography with unknown single-preparation input states: concepts and application to the qubit pair with internal exchange coupling},
\emph{Phys. Rev. A} \textbf{101}, 042332 (2020). \arx{1909.08401}.

\bibitem{HS} A.~Hulse and B.~Schumacher,
\href{https://doi.org/10.48550/arXiv.1907.04899}{Quantum meronomic frames},
\arx{1907.04899} (2019).

\bibitem{haug} T.~Haug,
\href{https://doi.org/10.48550/arXiv.2609.27128}{Efficient learning of Clifford-scrambled product states},
\arx{2609.27128} (2026).

\bibitem{aguilar} G.~Aguilar, S.~Jerbi, J.~Eisert and L.~Bittel,
\href{https://doi.org/10.48550/arXiv.2609.27565}{Efficient learning of Clifford disentanglers and typical $t$-doped unitaries with exponentially more $T$ gates},
\arx{2609.27565} (2026).

\bibitem{zeier} R.~Zeier and T.~Schulte-Herbr\"uggen,
\href{https://doi.org/10.1063/1.3657939}{Symmetry principles in quantum systems theory},
\emph{J. Math. Phys.} \textbf{52}, 113510 (2011). \arx{1012.5256}. \href{https://doi.org/10.1063/1.4904017}{Erratum}, \emph{J. Math. Phys.} \textbf{55}, 129901 (2014).

\bibitem{svz} J.~Slote, A.~Volberg and H.~Zhang,
\href{https://doi.org/10.48550/arXiv.2406.08509}{Noncommutative Bohnenblust--Hille inequality for qudit systems},
\arx{2406.08509} (2024).

\bibitem{dfko} I.~Dinur, E.~Friedgut, G.~Kindler and R.~O'Donnell,
\href{https://doi.org/10.1007/s11856-007-0068-9}{On the Fourier tails of bounded functions over the discrete cube},
\emph{Israel J. Math.} \textbf{160}, 389--412 (2007).

\bibitem{msw} A.~M\"uller-Hermes, D.~Stilck Fran\c{c}a and M.~M.~Wolf,
\href{https://doi.org/10.1063/1.4941136}{Entropy production of doubly stochastic quantum channels},
\emph{J. Math. Phys.} \textbf{57}, 022203 (2016). \arx{1505.04678}.

\bibitem{scott} A.~J.~Scott,
\href{https://doi.org/10.1088/0305-4470/39/43/009}{Tight informationally complete quantum measurements},
\emph{J. Phys. A: Math. Gen.} \textbf{39}, 13507--13530 (2006). \arx{quant-ph/0604049}.

\bibitem{QR} Y.~Li, \emph{Quantum Reconstruction from Operational Principles: Purification, Reversible Dynamics and Measurement Resources}, version~73, unpublished manuscript (2026).

\bibitem{mo} A.~Montanaro and T.~J.~Osborne,
\href{https://doi.org/10.4086/cjtcs.2010.001}{Quantum Boolean functions},
\emph{Chic. J. Theoret. Comput. Sci.} \textbf{2010}, Article~1 (2010). \arx{0810.2435}.

\bibitem{bgx} D.~P.~Blecher, L.~Gao and B.~Xu,
\href{https://doi.org/10.1016/j.jfa.2025.111132}{Geometric influences on quantum Boolean cubes},
\emph{J. Funct. Anal.} \textbf{289}, 111132 (2025). \arx{2409.00224}.

\bibitem{lieb} E.~H.~Lieb and J.~P.~Solovej,
\href{https://doi.org/10.1007/s00220-016-2596-9}{Proof of the Wehrl-type entropy conjecture for symmetric $SU(N)$ coherent states},
\emph{Commun. Math. Phys.} \textbf{348}, 567--578 (2016). \arx{1506.07633}.

\bibitem{bradler} K.~Br\'adler,
\href{https://doi.org/10.1109/TIT.2011.2158896}{An infinite sequence of additive channels: the classical capacity of cloning channels},
\emph{IEEE Trans. Inf. Theory} \textbf{57}, 5497--5503 (2011). \arx{0903.1638}.

\bibitem{mrw} A.~M\"uller-Hermes, D.~Reeb and M.~M.~Wolf,
\href{https://doi.org/10.1063/1.4927070}{Positivity of linear maps under tensor powers},
\emph{J. Math. Phys.} \textbf{57}, 015202 (2016). \arx{1502.05630}.

\bibitem{reverse} T.~Cubitt, M.~Kastoryano, A.~Montanaro and K.~Temme,
\href{https://doi.org/10.1063/1.4933219}{Quantum reverse hypercontractivity},
\emph{J. Math. Phys.} \textbf{56}, 102204 (2015). \arx{1504.06143}.

\bibitem{erasure} Z.~Bao, Y.~Dong, F.~Ou and P.~Yao,
\href{https://doi.org/10.1109/TIT.2025.3566485}{Hypercontractivity for quantum erasure channels via variable multipartite log-Sobolev inequality},
\emph{IEEE Trans. Inf. Theory} \textbf{71}, 5400--5417 (2025). \arx{2311.14321}.

\bibitem{aud} K.~M.~R.~Audenaert,
\href{https://doi.org/10.1016/j.laa.2012.03.015}{Trace inequalities for completely monotone functions and Bernstein functions},
\emph{Linear Algebra Appl.} \textbf{437}, 601--611 (2012). \arx{1109.3057}.

\bibitem{sagnol} G.~Sagnol,
\href{https://doi.org/10.1016/j.dam.2012.07.016}{Approximation of a maximum-submodular-coverage problem involving spectral functions, with application to experimental designs},
\emph{Discrete Appl. Math.} \textbf{161}, 258--276 (2013). \arx{1007.4152}.

\bibitem{cb} J.~Kochanowski, O.~Fawzi and C.~Rouz\'e,
\href{https://doi.org/10.48550/arXiv.2604.14055}{Two-Indexed Schatten Quasi-Norms with Applications to Quantum Information Theory},
\arx{2604.14055} (2026).

\bibitem{cbmulti} J.~Kochanowski,
\href{https://doi.org/10.48550/arXiv.2610.04023}{Multi-Indexed Schatten Quasi- and Anti-Norms and Additivity of Conditional R\'enyi Entropies},
\arx{2610.04023} (2026).

\bibitem{tbh} M.~Tomamichel, M.~Berta and M.~Hayashi,
\href{https://doi.org/10.1063/1.4892761}{Relating different quantum generalizations of the conditional R\'enyi entropy},
\emph{J. Math. Phys.} \textbf{55}, 082206 (2014). \arx{1311.3887}.

\bibitem{sakai} Y.~Sakai and K.-I.~Iwata,
\href{https://doi.org/10.1109/ISIT.2017.8007075}{Sharp bounds on Arimoto's conditional R\'enyi entropies between two distinct orders},
in \emph{Proc. IEEE Int. Symp. Inf. Theory}, 2975--2979 (2017). Extended version \arx{1702.00014}.

\bibitem{vddm} M.~Van den Nest, J.~Dehaene and B.~De Moor,
\href{https://doi.org/10.1103/PhysRevA.69.022316}{Graphical description of the action of local Clifford transformations on graph states},
\emph{Phys. Rev. A} \textbf{69}, 022316 (2004). \arx{quant-ph/0308151}.
\end{thebibliography}
\endgroup
\end{document}